\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype,booktabs,needspace,graphicx,array}
\usepackage[letterpaper,margin=1.08in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{
  pdftitle={Forms of affine spaces in positive characteristic},
  pdfauthor={Timofey Fedorov},
  pdfsubject={Forms of affine spaces and additive group actions},
  pdfkeywords={Forms of affine space, finite fields, additive group actions}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{maintheorem}{Theorem}
\newtheorem{maincorollary}[maintheorem]{Corollary}

\newcommand{\OO}{\mathcal O}
\numberwithin{equation}{section}

\theoremstyle{definition}

\newcommand{\A}{\mathbb A}
\newcommand{\F}{\mathbb F}
\newcommand{\Ga}{\mathbb G_{\mathrm a}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\Nm}{N}

\DeclareMathOperator{\Hom}{Hom}
\newcommand{\Gm}{\mathbb G_{\mathrm m}}
\newcommand{\kk}{\overline{k}}
\newtheorem{remark}[theorem]{Remark}
\title{Forms of affine spaces in positive characteristic}
\author{Timofey Fedorov}
\address{National Research University Higher School of Economics, Moscow, \mbox{Russia}.}
\email{tsfedorov@edu.hse.ru}
\date{}

\begin{document}
\raggedbottom

\begin{abstract}
We construct nontrivial forms of affine spaces over fields of positive
characteristic and characterize the field extensions over which they
split. In particular, over every finite field and in every dimension
at least four, there are countably infinitely many pairwise nonisomorphic
forms of affine space that can be realized as smooth hypersurfaces.
More generally, let $k$ be a field of positive characteristic and let
$E$ be a finite \'etale $k$-algebra of rank $d\geq2$ admitting no
$k$-algebra homomorphism to $k$. For every $n\geq d+2$, we construct
nontrivial separable forms of $\A^n$ that split over an extension $K/k$
precisely when there is a $k$-algebra homomorphism $E\to K$.
There are exactly $\max(\aleph_0,|k|)$ $k$-isomorphism classes of
forms with this property.

Over an imperfect field $k$ of positive characteristic, for every
nontrivial finite purely inseparable extension $L/k$ and every $n\geq1$,
we construct $|k|$ pairwise nonisomorphic forms of $\A^n$ with smallest
splitting field $L$. For $n\geq d+2$, we also construct $|k|$ pairwise
nonisomorphic forms that split precisely over the extensions satisfying
both of the above splitting conditions.
\end{abstract}

\maketitle
\tableofcontents

\section*{Introduction}

A \emph{form} of $\A^n$ over a field $k$ is a $k$-variety $X$ such
that $X_{\kk}\simeq_{\kk}\A^n_{\kk}$ for an algebraic closure $\kk$ of $k$.
We say that $X$ \emph{splits} over a field extension $K/k$ if
$X_K\simeq_K\A^n_K$. A form is \emph{trivial} if it splits over $k$
and \emph{separable} if it splits over a finite separable extension
of $k$.

By a theorem of Kambayashi \cite{Kambayashi}, every separable form
of the affine plane over a field is trivial. The question of whether
an affine space of dimension at least three over a finite field admits
a nontrivial form was raised by Cotner \cite[Remark~2.12]{Cotner}.
We answer this question affirmatively in every dimension at least
four. More generally, we prove the following theorem.

\begin{maintheorem}\label{thm:count}
Let $k$ be a field of characteristic $p>0$, let $E$ be a finite
\'etale $k$-algebra of rank $d\geq2$ such that
$\Hom_{k\text{-alg}}(E,k)=\varnothing$, and let $n\geq d+2$.
There exist nontrivial separable forms $X$ of $\A^n$ over $k$
with the following property: for every field extension $K/k$, one has
\[
 X_K\simeq_K\A^n_K
 \quad\Longleftrightarrow\quad
 \Hom_{k\text{-alg}}(E,K)\ne\varnothing.
\]
For fixed $k$, $E$ and $n$, there are exactly
$\max(\aleph_0,|k|)$ $k$-isomorphism classes of forms
satisfying this property.
\end{maintheorem}

By Proposition~\ref{prop:quotient}, the $k$-isomorphism class of
each form $X$ constructed in the proof of Theorem~\ref{thm:count}
determines the $k$-algebra $E$ up to isomorphism, whereas the
splitting extensions of $X$ need not determine $E$.

\begin{maincorollary}\label{cor:finite}
For every finite field $\F_q$, every $n\geq4$, and every integer
$2\leq d\leq n-2$, there are countably infinitely many pairwise
nonisomorphic smooth hypersurfaces $X$ over $\F_q$ such that
\[
  X_{\F_{q^m}}\simeq\A^n_{\F_{q^m}}\quad\Longleftrightarrow\quad d\mid m
        \qquad(m\geq1).
\]
\end{maincorollary}

For example, let $q$ be a power of a prime $p$ and choose
$\theta\in\F_{q^2}\setminus\F_q$. The fourfold $X\subset\A^5_{\F_q}$
with coordinates $a,b,z,t,w$ and equation
\[
 a^2+(\theta+\theta^q)ab+\theta^{q+1}b^2
       =z^{p^2}+t^{p(2p-1)}+t
\]
satisfies
\[
 X_{\F_{q^m}}\simeq\A^4_{\F_{q^m}}
 \quad\Longleftrightarrow\quad 2\mid m.
\]
In particular, over $\F_2$ and $\F_3$ we obtain the fourfolds
with equations
\[
 a^2+ab+b^2=z^4+t^6+t,\qquad
 a^2+b^2=z^9+t^{15}+t,
\]
respectively. In Remark~\ref{rem:quadratic}, we give explicit
equations for infinitely many pairwise nonisomorphic forms
of $\A^4$ over every finite field.

We construct the examples in Theorem~\ref{thm:count} as cylinders
over hypersurfaces whose defining equations involve the norm of
a finite \'etale algebra. Let $E$ be a finite \'etale $k$-algebra,
that is, a product of finite separable field extensions of $k$.
For a $k$-algebra $R$ and an element $e\in E\otimes_k R$, write
$\Nm_{E/k}(e)$ for the determinant of the $R$-linear endomorphism
of $E\otimes_k R$ given by multiplication by $e$.
We write $k^p=\{c^p:c\in k\}$.

We outline the proof of Theorem~\ref{thm:count}, starting with the
splitting criterion established in Proposition~\ref{thm:forms}.
For $k,E,n$ as in Theorem~\ref{thm:count}, put $r=n-d-1$ and choose
a $k$-basis $\beta_1,\ldots,\beta_d$ of $E$. Let
$a_1,\ldots,a_d,z,t_1,\ldots,t_r$ be coordinates on $\A^n_k$.
Define the norm polynomial of $E$ associated with the chosen basis by
\[
 N=\Nm_{E/k}\left(\sum_{i=1}^d\beta_i a_i\right)
 \in k[a_1,\ldots,a_d].
\]
Choose a positive power $Q$ of $p$, integers $s_1,\ldots,s_r>1$
and a monic polynomial $h\in k^p[T]$ of degree $s_1$ as in
Proposition~\ref{thm:forms}. In $k[z,t_1,\ldots,t_r]$ put
\[
 H=z^p+h(t_1)+\sum_{j=2}^r t_j^{s_j},\qquad f=H^Q+t_1.
\]
Let $Y\subset\A^n_k$ be the hypersurface defined by $N=f$ and put
$X=Y\times_k\A^1_k$.

The property of $f$ that we use to establish the splitting of $X$
is the following: by Lemma~\ref{lem:line}, there is an isomorphism
\[
 V(f)\simeq_k\A^{r-1}_k\times_k\A^1_k
\]
under which the restrictions of $t_2,\ldots,t_r$ to
$V(f)\subset\A^{r+1}_k$ are the coordinates on the first factor.

Let $K/k$ be a field extension admitting a $k$-algebra homomorphism
$E\to K$. Choose an isomorphism $E\otimes_k K\simeq K\times E_1$,
where $E_1$ is a finite \'etale $K$-algebra of rank $d-1$.
Choose a $K$-basis of $E_1$ and let $y,b_1,\ldots,b_{d-1}$
be the linear coordinates on $\A^d_K$ corresponding to this
decomposition and the chosen basis. In these coordinates we have
$N=yM$, where $M\in K[b_1,\ldots,b_{d-1}]$ is the norm polynomial
of $E_1$ associated with the chosen basis. Put
$\Lambda=K[b_1,\ldots,b_{d-1},t_2,\ldots,t_r]$.
The above isomorphism for $V(f)$ gives an isomorphism
$\Lambda[z,t_1]/(f)\simeq_\Lambda\Lambda[U]$ and hence
\[
 \Lambda[z,t_1]/(M,f)\simeq_\Lambda(\Lambda/(M))[U].
\]
Applying Gupta's theorem \cite{Gupta}, in the form stated in
\cite[Theorem~3.10]{GP}, to the equation $yM=f$, we obtain
\[
 K[X_K]\simeq_\Lambda\Lambda[U,V,W].
\]
Since $\Lambda$ is a polynomial algebra in $n-3$ variables over
$K$, it follows that $X$ splits over $K$.

To prove that $X$ does not split over a field extension $K/k$ with
$\Hom_{k\text{-alg}}(E,K)=\varnothing$, we show that $Y_K$ is rigid
over $K$, that is, every $\Ga$-action on $Y_K$ over $K$ is trivial.
Assign positive integral weights to the coordinates
$a_1,\ldots,a_d,z,t_1,\ldots,t_r$ as in \eqref{eq:weights} and consider
the induced filtration on $K[Y_K]$. The associated graded ring $G$
is the coordinate ring of the hypersurface
\[
 N=H_0^Q,\qquad H_0=z^p+\sum_{j=1}^r t_j^{s_j}.
\]
By the homogenization result in \cite[Theorem~2.2]{GP}, it suffices
to show that $G$ admits no nontrivial homogeneous $\Ga$-action
over $K$. The choice of weights is such that, for each variable
$b\in\{z,t_1,\ldots,t_r\}$, there is an integer $c_b>1$ that divides
the weights of all the other variables but not the weight of $b$.

Over a finite Galois extension $L/K$ splitting $E\otimes_k K$,
the equation $N=H_0^Q$ takes the form
\[
 \prod_{\sigma\in\Hom_{k\text{-alg}}(E,L)}x_\sigma=H_0^Q,
 \qquad x_\sigma=\sum_{i=1}^d\sigma(\beta_i)a_i.
\]
Suppose that $\rho$ is a nontrivial homogeneous $\Ga$-action on $G$
over $K$. Using the divisibility properties of the weights and
the above equation, we show that exactly one element
$b\in\{z,t_1,\ldots,t_r\}$ is moved by $\rho$.
Moreover, its degree in the action parameter is the least positive
such degree (Lemma~\ref{lem:weights}). Let $I$ be the invariant ring
of the action on $G_L=G\otimes_K L$ obtained from $\rho$ by extension
of scalars, and put $F=\Frac I$. We use the minimality of this degree
to identify the localization of $G_L$ at $I\setminus\{0\}$ with
the polynomial ring $F[b]$ (Lemma~\ref{lem:slice}).
The two main ingredients in the Galois argument are the pairwise
coprimality of the $x_\sigma$ in $F[b]$ and the irreducibility of
$H_0$ in this ring. To establish the latter, we use the irreducibility
of $H_0$ in $L[z,t_1,\ldots,t_r]$ and the fact that the subfield of
$F$ generated over $L$ by the elements of
$\{z,t_1,\ldots,t_r\}\setminus\{b\}$ is algebraically closed in $F$.
It follows that exactly one of the factors $x_\sigma$ has positive
degree in $b$. Since $\rho$ is defined over $K$, the Galois group
$\Gal(L/K)$ preserves $F$, fixes $b$ and permutes the factors
$x_\sigma$. It must therefore fix the unique factor of positive
degree in $b$. The corresponding homomorphism $\sigma:E\to L$
has image in $K$, contrary to our assumption.

Having established the rigidity of $Y_K$, we apply the theorem
of Crachiola and Makar-Limanov \cite[Theorem~3.1]{CM} to compute
the Makar-Limanov invariant of $K[X_K]$, that is, the intersection
of the invariant rings of all $\Ga$-actions on $X_K$ over $K$.
We obtain
\[
 \operatorname{ML}_K(K[X_K])=K[Y_K].
\]
Since $K[Y_K]\ne K$, whereas the Makar-Limanov invariant of a
polynomial ring over $K$ is $K$, the form $X$ does not split over
$K$. For $K=k$, this equality also allows us to recover $Y$ up to
$k$-isomorphism from $X$.

Having established the splitting criterion, we fix $Q>d$ and suitable
integers $s_2,\ldots,s_r$, and vary the polynomial $h$. In
\eqref{eq:construction-f}, we take $s_1=s$ and $h=h_\xi$, where
\[
 h_\xi(T)=T^s+T^{s-p^2}+\xi^pT,
\]
$s$ ranges over an infinite set of suitably chosen integers and
$\xi\in k$. Denote the corresponding hypersurfaces and their cylinders
by $Y_{s,\xi}$ and $X_{s,\xi}$, respectively. All the forms $X_{s,\xi}$
have the splitting extensions described in Theorem~\ref{thm:count}.

To distinguish these cylinders, we compare their bases $Y_{s,\xi}$.
For each $Y=Y_{s,\xi}$, the choice $Q>d$ allows us to use the filtration
of $k[Y]$ to recover the subalgebra $B=k[z,t_1,\ldots,t_r]$ as the
intersection of the invariant rings of all actions of $k$-tori on $Y$.
Let $\pi:Y\to\Spec B$ be the morphism corresponding to the inclusion
$B\subset k[Y]$. The locus of points of $\Spec B$ over which $\pi$
has reducible geometric fibers determines the reduced divisor
$V(f)\subset\Spec B$. Moreover, over a finite Galois splitting field
$L/k$ of $E$, the set of irreducible components of
$\pi_L^{-1}(V(f)_L)$ is isomorphic as a $\Gal(L/k)$-set to
$\Hom_{k\text{-alg}}(E,L)$. Thus the isomorphism class of the cylinder
determines both the pair $(B,(f))$ and the \'etale algebra $E$
up to $k$-isomorphism (Proposition~\ref{prop:quotient}).

To distinguish the defining polynomials $f$, we need more information
than is provided by the associated graded ring $G$, which for fixed
$s$ is independent of $\xi$. We introduce a second filtration, now on
$B$, in which $f$ has degree zero.
For two members $X_{s,\xi}$ and $X_{s',\xi'}$ of the family, denote by
$B,f,H$ and $B',f',H'$ the corresponding polynomial rings and the
polynomials defined in \eqref{eq:construction-f}. By comparing the
degrees of rational differential forms, in particular the form
$dz\wedge dt_1\wedge\cdots\wedge dt_r$ on $\Spec B$ and the analogous
form on $\Spec B'$, we show that if a $k$-algebra isomorphism
$\varphi:B'\xrightarrow{\sim}B$ satisfies $\varphi(f')=\lambda f$
for some $\lambda\in k^\times$, then $s=s'$ and
\[
 \varphi(H')=bH+C(f)\qquad(b\in k^\times,\ C\in k[T])
\]
(Proposition~\ref{prop:volume}). These
restrictions allow us to distinguish $\xi$ for fixed $s$ by comparing
the coefficients of the derivatives of the polynomials $h_\xi$.
As $s$ and $\xi$ vary, we obtain $\max(\aleph_0,|k|)$ pairwise
nonisomorphic forms of $\A^n$ over $k$. Corollary~\ref{cor:finite}
follows by specializing the construction to $k=\F_q$ and
$E=\F_{q^d}$, for which the splitting criterion over $\F_{q^m}$
is precisely the divisibility condition $d\mid m$.

Over imperfect fields, the situation is different: nontrivial forms
of affine space exist already in dimension one.

\Needspace{12\baselineskip}
\begin{maintheorem}\label{thm:mixed}
Let $L/k$ be a nontrivial finite purely inseparable extension of
fields of characteristic $p>0$.
\begin{enumerate}
\item For every $n\geq1$, there exist $|k|$ pairwise nonisomorphic
smooth hypersurfaces $X$ in $\A^{n+1}_k$ with the following property:
for every field extension $K/k$, one has
\[
 X_K\simeq_K\A^n_K
 \quad\Longleftrightarrow\quad
 \Hom_{k\text{-alg}}(L,K)\ne\varnothing.
\]
\item For every finite \'etale $k$-algebra $E$ of rank $d\geq2$
such that $\Hom_{k\text{-alg}}(E,k)=\varnothing$ and every $n\geq d+2$,
there exist $|k|$ pairwise nonisomorphic smooth hypersurfaces $X$
in $\A^{n+1}_k$ with the following property: for every field
extension $K/k$, one has
\[
 X_K\simeq_K\A^n_K
 \quad\Longleftrightarrow\quad
 \Hom_{k\text{-alg}}(E,K)\ne\varnothing
 \text{ and }
 \Hom_{k\text{-alg}}(L,K)\ne\varnothing.
\]
Each of these hypersurfaces admits only the trivial action of
$\Ga$ over $k$.
\end{enumerate}
\end{maintheorem}

For part~(1), we construct a family of forms $C$ of the additive
group of the type classified by Russell \cite[Theorem~2.1]{Russell}.
These forms are analogous to the classical example $y^p=x+ax^p$ with
$a\in k\setminus k^p$ discussed in his paper. We choose the
coefficients of the defining equations so that $L$ is the smallest
splitting field of each curve (cf. \cite[Corollary~2.3.1]{Russell}).
The key property of these curves is that every $K$-morphism
from an affine space over $K$ to $C_K$ is constant whenever
$L$ does not embed in $K$ over $k$ (Lemma~\ref{lem:pure}).
We use this property to characterize the splitting extensions
of the products $C\times_k\A^{n-1}_k$ and to reduce the comparison
of their isomorphism classes to that of the curves
(Lemma~\ref{lem:retract}).

For part~(2), we fix a hypersurface $Y$ as in
Proposition~\ref{thm:forms}, choosing $Q$ divisible by the power $q$
of $p$ occurring in the equations of the curves $C$ in \eqref{eq:pure}.
We consider the products $Z=Y\times_k C$, where $C$ ranges over the
family of curves used in the proof of part~(1). The constancy of
morphisms from affine spaces over $K$ to $C_K$ when $L$ does not
embed in $K$ over $k$ implies that $Z$ cannot split over such an
extension $K/k$. Over any extension $K/k$ admitting a $k$-embedding
$L\hookrightarrow K$, the curve $C_K$ is isomorphic to $\A^1_K$.
We then apply the splitting criterion in Proposition~\ref{thm:forms}
to the cylinder $Y_K\times_K\A^1_K$. The choice of $Q$ allows us to
change the two coordinates on the affine plane containing $C$ and
eliminate $t_1$ from the two defining equations of the product,
thereby realizing $Z$ as a hypersurface in $\A^{n+1}_k$.

To distinguish the isomorphism classes of the products $Z$, we choose
a finite separable extension $F/k$ admitting a $k$-algebra homomorphism
$E\to F$ (for instance, a field factor of $E$). By
Proposition~\ref{thm:forms}, we have
$Y_F\times_F\A^1_F\simeq_F\A^n_F$, so $Y_F$ is a retract of an affine
space. Since $F/k$ is separable and $L/k$ is nontrivial and purely
inseparable, the curves $C_F$ remain nontrivial forms of the affine
line. We use Lemma~\ref{lem:retract} over $F$ to reduce the problem
of distinguishing the products over $k$ to that of distinguishing
the curves after extension of scalars to $F$.

Finally, to establish the rigidity of $Z$ over $k$, we use the fact
that the geometric integrality of $Z$ excludes a $k$-embedding
$L\hookrightarrow k(Z)$. Applying the constancy property of
morphisms from $\A^1_{k(Z)}$ to $C_{k(Z)}$ to the orbit of the
generic point of $Z$ under a $\Ga$-action, we show that every such
action preserves the projection $Z\to C$. The problem is thus
reduced to the rigidity of its generic fiber $Y_{k(C)}$ over $k(C)$.
For this we apply Proposition~\ref{thm:forms}, since the geometric
integrality of $C$ implies that
$\Hom_{k\text{-alg}}(E,k(C))=\varnothing$.

\medskip
\noindent\emph{Related work.} Proposition~\ref{thm:forms} gives counterexamples in positive characteristic
to the assertion in \cite{Sub} that every separable form of affine
space is trivial. In characteristic zero, Asok, Dubouloz, Wendt and
Wittich \cite[Section~1.2]{ADWW} announce the existence of nontrivial
real forms of $\A^4$, leaving their construction to a subsequent paper.

The paper is organized as follows. In Section~\ref{sec:coordinates},
we establish the isomorphism for $V(f)$ used in the construction of
the cylinders. Section~\ref{sec:actions} recalls some facts concerning
additive group actions. We prove the splitting criterion
(Proposition~\ref{thm:forms}) in Section~\ref{sec:obstruction}.
In Section~\ref{sec:torus}, we recover the \'etale algebra $E$ and the
divisor $f=0$ from the isomorphism class of the cylinder. We use these
results in Section~\ref{sec:separation} to prove Theorem~\ref{thm:count}
and Corollary~\ref{cor:finite}. Finally, Section~\ref{sec:pure} contains
the proof of Theorem~\ref{thm:mixed}.

\medskip
\noindent\emph{Notation and conventions.} All rings are commutative with identity, and homomorphisms of algebras
preserve the identity. For a field $F$ and $F$-algebras $R,S$, we
write $\Hom_{F\text{-alg}}(R,S)$ for the set of $F$-algebra
homomorphisms $R\to S$.

For a field $F$, let $\overline{F}$ denote an algebraic closure of $F$.
If $K/F$ is a field extension, we write
$X_K=X\times_{\Spec F}\Spec K$ for an $F$-scheme $X$ and
$D_K=D\otimes_F K$ for an $F$-algebra $D$. For an affine $F$-scheme
$X$, we write $F[X]=\Gamma(X,\OO_X)$, and for an integral
$F$-variety $X$ we denote its field of rational functions by $F(X)$.
We denote by $\mathbb G_{\mathrm a,F}$ and $\mathbb G_{\mathrm m,F}$
the additive and multiplicative group schemes over $F$, respectively.
We omit the subscript $F$ in $\A^n_F$, $\mathbb G_{\mathrm a,F}$
and $\mathbb G_{\mathrm m,F}$ when the ground field is clear.

If $F$ has characteristic $p>0$ and $q$ is a power of $p$, we put
$F^q=\{a^q:a\in F\}$.

\section{The hypersurface \texorpdfstring{$f=0$}{f=0}}\label{sec:coordinates}

\begin{lemma}\label{lem:line}
Let $\Lambda$ be a domain of characteristic $p>0$, let $B\in\Lambda$
and let $Q$ be a positive power of $p$ with $Q\geq p$. Suppose
$h,\widetilde h\in\Lambda[T]$ satisfy $\widetilde h(T)^p=h(T^p)$.
In $\Lambda[z,t]$ put
\[
 H=z^p+h(t)+B,\qquad f=H^Q+t,\qquad
 \eta=z+\widetilde h(-H^{Q/p}).
\]
Let $\Lambda[U]$ be the polynomial ring in one variable over $\Lambda$. Put
\[
 J(U)=U^p+B,\quad P(U)=U-\widetilde h(-J(U)^{Q/p}),
 \quad R(U)=-J(U)^Q.
\]
Let $\varphi:\Lambda[U]\to\Lambda[z,t]/(f)$ be the
$\Lambda$-algebra homomorphism sending $U$ to the class of $\eta$.
Then $\varphi$ is an isomorphism, and its inverse sends the classes
of $z$ and $t$ to $P(U)$ and $R(U)$, respectively.
\end{lemma}

\begin{proof}
For each $g\in\Lambda[z,t]$, denote by $\bar g$ its class in
$\Lambda[z,t]/(f)$. Since $\bar t=-\bar H^Q$, we have
\[
 \bar\eta^p=\bar z^p+h(-\bar H^Q)=\bar z^p+h(\bar t),
 \qquad J(\bar\eta)=\bar H.
\]
Hence $P(\bar\eta)=\bar z$ and $R(\bar\eta)=\bar t$, so
$\varphi$ is surjective.

In $\Lambda[U]$ we have
\[
 P(U)^p=U^p-h(-J(U)^Q)=U^p-h(R(U)).
\]
Consequently,
\[
 H(P(U),R(U))=J(U),\qquad
 f(P(U),R(U))=J(U)^Q+R(U)=0.
\]
Thus there is a $\Lambda$-algebra homomorphism
$\psi:\Lambda[z,t]/(f)\to\Lambda[U]$ sending $\bar z$ to $P(U)$
and $\bar t$ to $R(U)$. Moreover,
\[
 \psi(\bar\eta)=P(U)+\widetilde h(-J(U)^{Q/p})=U.
\]
Hence $\psi\circ\varphi=\operatorname{id}_{\Lambda[U]}$. Since
$\varphi$ is surjective, it follows that $\varphi$ and $\psi$
are inverse isomorphisms.
\end{proof}

\Needspace{10\baselineskip}
\section{Additive group actions}\label{sec:actions}

Let $D$ be a domain over a field $K$ and let $D[S,T]$ be the
polynomial ring in two variables over $D$. Given a $K$-algebra
homomorphism
\[
 \rho_T:D\longrightarrow D[T],\qquad
 \rho_T(b)=\sum_{i\geq0}D_i(b)T^i,
\]
let $\rho_S:D[T]\to D[S,T]$ be the $K$-algebra homomorphism
such that
\[
 \rho_S(b)=\sum_{i\geq0}D_i(b)S^i\quad(b\in D),\qquad
 \rho_S(T)=T.
\]
Denote by $\rho_0$ and $\rho_{S+T}$ the homomorphisms obtained
from $\rho_T$ by substituting $0$ and $S+T$ for $T$, respectively.
The homomorphism $\rho_T$ defines an action $\rho$ of $\Ga$ on
$\Spec D$ over $K$ if
\[
 \rho_0=\operatorname{id}_D,\qquad
 \rho_S\circ\rho_T=\rho_{S+T}.
\]
We also call $\rho$ an action on $D$.

An element $b\in D$ is called \emph{$\rho$-invariant} if
$\rho_T(b)=b$. We denote by $D^\rho$ the subring of
$\rho$-invariant elements. We say that $D$, or $\Spec D$, is
\emph{rigid over $K$} if every $\Ga$-action on $\Spec D$ over $K$
is trivial, that is, if $D^\rho=D$ for every such action.
For each nonzero $b\in D$, put $\nu(b)=\deg_T\rho_T(b)$.
Since $D$ is a domain,
\begin{equation}\label{eq:product}
 \nu(bc)=\nu(b)+\nu(c)\qquad (b,c\ne 0).
\end{equation}
In particular, if $bc\in D^\rho\setminus\{0\}$, then $b,c\in D^\rho$.

The \emph{Makar-Limanov invariant} of $D$ over $K$ is the subring
\[
 \operatorname{ML}_K(D)=\bigcap_\rho D^\rho,
\]
where $\rho$ ranges over all $\Ga$-actions on $\Spec D$ over $K$
(see \cite[Section~2]{GP}). Thus $D$ is rigid over $K$ if and only
if $\operatorname{ML}_K(D)=D$.

We recall the argument of Crachiola and Makar-Limanov
\cite[Lemmas~2.1 and~2.2]{CM}.

\begin{lemma}\label{lem:slice}
Let $K$ be a field of characteristic $p>0$ and let $\rho$ be a
nontrivial $\Ga$-action on a $K$-domain $D$, given by
$\rho_T:D\to D[T]$. Let $\ell$ be the least positive value of
$\nu(b)=\deg_T\rho_T(b)$ for $0\ne b\in D$. Then $\ell=p^e$
for some integer $e\geq0$, and $\ell\mid\nu(b)$ for every
nonzero $b\in D$. Put $S=D^\rho\setminus\{0\}$ and
$F=\Frac(D^\rho)$. For every $v\in D$ with $\nu(v)=\ell$,
the localization $S^{-1}D$ is the polynomial ring $F[v]$
in one variable.
\end{lemma}

\begin{proof}
For $b\in D$, comparing the coefficients of $T^iS^j$ in the equality
$\rho_S(\rho_T(b))=\rho_{S+T}(b)$, we obtain
\begin{equation}\label{eq:iterative}
 D_j(D_i(b))=\binom{i+j}{i}D_{i+j}(b)
 \qquad(i,j\geq0).
\end{equation}
Let $b\in D$ be nonzero and put $N=\nu(b)$. By
\eqref{eq:iterative}, we have $D_j(D_N(b))=0$ for every $j>0$,
so $D_N(b)\in D^\rho$.

Suppose that $N>0$. Let $h$ be the largest power of $p$ dividing
$N$ and write $N=hm$, where $m$ is a positive integer prime to $p$.
Comparing the coefficients of $X^h$ in the identity
$(1+X)^N=(1+X^h)^m$ in $K[X]$, we obtain $\binom{N}{h}=m$ in $K$.
In particular, $\binom{N}{h}\ne0$ in $K$.
By \eqref{eq:iterative}, we have
\[
 D_h(D_{N-h}(b))=\binom{N}{h}D_N(b)\ne0,\qquad
 D_j(D_{N-h}(b))=0\quad(j>h).
\]
Thus $\nu(D_{N-h}(b))=h$. By the definition of $\ell$, we have
$\ell\leq h$. Taking $b$ with $\nu(b)=\ell$, we obtain $h=\ell$,
so $\ell$ is a power of $p$. For every nonzero $b$ with
$N=\nu(b)>0$, both $\ell$ and $h$ are powers of $p$ and
$\ell\leq h$, whence $\ell\mid h\mid N$.

Since $S\subseteq D^\rho$, the action $\rho$ extends to an action
$\widetilde\rho$ on $S^{-1}D$, given by
\[
 \widetilde\rho_T(b/s)=\rho_T(b)/s\qquad(b\in D,\ s\in S).
\]
The invariant ring of $\widetilde\rho$ is $F$, and the degree
function $\nu$ extends to the nonzero elements of $S^{-1}D$ by
\[
 \nu(b/s)=\deg_T\widetilde\rho_T(b/s)=\nu(b)
 \qquad(b\ne0,\ s\in S).
\]

We show by induction on $\nu(u)$ that every nonzero
$u\in S^{-1}D$ belongs to $F[v]$. If $\nu(u)=0$, then $u\in F$.
Suppose that $\nu(u)=j\ell>0$. Let $a,a'\in F^\times$ be the
leading coefficients of $\widetilde\rho_T(u)$ and $\widetilde\rho_T(v^j)$,
respectively. Then $u-(a/a')v^j$ is either zero or has
strictly smaller $\nu$ than $u$. By induction, it belongs
to $F[v]$, and hence so does $u$. Thus $S^{-1}D=F[v]$.
By \eqref{eq:product}, $\nu(v^j)=j\ell$ for $j\geq0$.
Consequently, the powers of $v$ are linearly independent
over $F$, so $v$ is transcendental over $F$.
\end{proof}

Let $G=\bigoplus_{j\geq0}G_j$ be a graded $K$-algebra and put
$G_a=0$ for $a\in\Q\setminus\Z_{\geq0}$. An action $\rho$ of
$\Ga$ on $G$, given by $\rho_T=\sum_{i\geq0}D_iT^i$, is called
\emph{homogeneous} if there exists $\lambda\in\Q$ such that
\[
 D_i(G_j)\subseteq G_{j+i\lambda}\qquad(i,j\geq0).
\]
Equivalently, $\rho_T:G\to G[T]$ preserves the grading when $T$
is assigned degree $-\lambda$. We say that $\rho$ is homogeneous
of degree $\lambda$; for a nontrivial action, $\lambda$ is uniquely
determined.

\section{The splitting criterion}\label{sec:obstruction}

\subsection{Weights of the generators}
Let $A$ be a $\Z$-graded domain of characteristic zero generated over
its degree-zero subring $A_0$ by nonzero homogeneous elements
$u_1,\ldots,u_N$ of nonzero degree. Let $J$ be the set of indices $j$
such that $\deg u_j$ does not belong to the subgroup of $\Z$ generated
by the degrees of $u_i$ with $i\ne j$. By a result of Daigle,
Freudenburg, and Moser-Jauslin \cite[Corollary~6.3]{DFM}, for every
homogeneous locally nilpotent derivation $\partial$ of $A$ we have
$\partial^2(u_j)=0$ for all $j\in J$, and $\partial(u_j)\ne0$ for
at most one $j\in J$. The following lemma gives an analogue of this
result for $\Ga$-actions in positive characteristic.

\begin{lemma}\label{lem:weights}
Let $K$ be a field of characteristic $p>0$ and let
$G=\bigoplus_{n\geq0}G_n$ be a graded $K$-algebra. Suppose that
$G$ is an integral domain generated over $K$ by nonzero homogeneous
elements $u_1,\ldots,u_N$. Let $J\subseteq\{1,\ldots,N\}$.
Suppose that for each $j\in J$ there is an integer $c_j>1$ such that
\[
 c_j\nmid\deg u_j,\qquad c_j\mid\deg u_i\quad\text{for all }i\ne j.
\]
Let $\rho$ be a nontrivial homogeneous $\Ga$-action on $G$ over $K$.
For $0\ne b\in G$, put $\nu(b)=\deg_T\rho_T(b)$. Then at most one
index $j\in J$ satisfies $u_j\notin G^\rho$. For any such index,
\[
 \nu(u_j)=\min\{\nu(b)\mid b\in G\setminus G^\rho\}.
\]
\end{lemma}

\begin{proof}
Let $\ell$ be the least positive value of $\nu$ on $G\setminus\{0\}$.
If $b=\sum_j b_j\ne0$ with $b_j\in G_j$, then
\[
 \nu(b)=\max_{j:\,b_j\ne0}\nu(b_j).
\]
Indeed, for each $i\geq0$, the nonzero coefficients of $T^i$ in the
polynomials $\rho_T(b_j)$ have distinct degrees and hence cannot
cancel. Thus we may choose a homogeneous $v$ with $\nu(v)=\ell$.

Fix $j\in J$ such that $u_j\notin G^\rho$. If a nonzero homogeneous
$b\in G$ has degree not divisible by $c_j$, then every monomial of
degree $\deg b$ in the generators $u_1,\ldots,u_N$ contains $u_j$
as a factor. Since $b$ is a linear combination of such monomials,
we have $b\in u_jG$. By \eqref{eq:product}, this implies
$\nu(b)\geq\nu(u_j)>0$. Thus the degree of every nonzero homogeneous
element of $G^\rho$ is divisible by $c_j$.

By Lemma~\ref{lem:slice}, there is an integer $a\geq1$ such that
$\nu(u_j)=a\ell$. Let $\lambda$ be the degree of the homogeneous action
$\rho$. By \eqref{eq:iterative}, the leading coefficients
of $\rho_T(u_j)$ and $\rho_T(v)$ belong to $G^\rho$. They are
nonzero and homogeneous of degrees $\deg u_j+a\ell\lambda$ and
$\deg v+\ell\lambda$, respectively. Both degrees are therefore
integers divisible by $c_j$, so
\[
 \deg u_j-a\deg v
 = (\deg u_j+a\ell\lambda)-a(\deg v+\ell\lambda)
 \equiv 0\pmod{c_j}.
\]
Since $c_j\nmid\deg u_j$, we have $c_j\nmid\deg v$. It follows that
$v\in u_jG$ and hence, by \eqref{eq:product},
\[
 \ell\leq\nu(u_j)\leq\nu(v)=\ell.
\]
Thus $\nu(u_j)=\ell$ for every $j\in J$ with $u_j\notin G^\rho$.

Suppose that there are distinct indices $j,j'\in J$ such that
$u_j,u_{j'}\notin G^\rho$. Then neither $c_j$ nor $c_{j'}$ divides
$\deg v$. Every monomial of degree $\deg v$ in the generators must
therefore contain both $u_j$ and $u_{j'}$ as factors. Consequently,
$v\in u_ju_{j'}G$, and \eqref{eq:product} gives
$\ell=\nu(v)\geq\nu(u_j)+\nu(u_{j'})=2\ell$, a contradiction.
\end{proof}

\subsection{Pairwise coprimality of the coordinate functions}

\begin{lemma}\label{lem:coprime}
Let $L$ be a field of characteristic $p>0$, let $d\geq2$ and
$r\geq1$, and let $0\ne\Phi\in L[z,t_1,\ldots,t_r]$. Put
\[
 B=L[x_1,\ldots,x_d,z,t_1,\ldots,t_r]/(x_1\cdots x_d-\Phi).
\]
Then $B$ is an integral domain. Denote by $\bar x_i$ the class
of $x_i$ in $B$ for $1\leq i\leq d$. For every nontrivial
$\Ga$-action $\rho$ on $B$ over $L$, putting
$S=B^\rho\setminus\{0\}$, we have
\[
 (\bar x_i,\bar x_j)S^{-1}B=S^{-1}B\qquad(1\leq i<j\leq d).
\]
\end{lemma}

\begin{proof}
The polynomial $x_1\cdots x_d-\Phi$ is irreducible by Gauss's
lemma, since it has degree one in $x_d$ and its coefficients
$x_1\cdots x_{d-1}$ and $-\Phi$ are relatively prime in
$L[x_1,\ldots,x_{d-1},z,t_1,\ldots,t_r]$. Thus $B$ is an integral
domain. The natural homomorphism $L[z,t_1,\ldots,t_r]\to B$ is
injective, since every nonzero element of the ideal
$(x_1\cdots x_d-\Phi)$ has positive degree in $x_d$. For each
$g\in L[z,t_1,\ldots,t_r]$, denote by $\bar g$ its image in $B$.

By Lemma~\ref{lem:slice}, $S^{-1}B$ is a polynomial ring in one
variable over $\Frac(B^\rho)$, so $\dim S^{-1}B=1$. Suppose that
$(\bar x_i,\bar x_j)S^{-1}B$ is a proper ideal for some
$1\leq i<j\leq d$. Choose a prime ideal $\mathfrak q$ of $S^{-1}B$
containing $(\bar x_i,\bar x_j)S^{-1}B$, and let $\mathfrak p$
be its inverse image under the natural homomorphism
$B\to S^{-1}B$. Since $\bar\Phi=\bar x_1\cdots\bar x_d\in\mathfrak p$,
there is an irreducible factor $\pi$ of $\Phi$ in
$L[z,t_1,\ldots,t_r]$ such that $\bar\pi\in\mathfrak p$. We have
\[
 B/(\bar x_i,\bar\pi)\simeq
 \bigl(L[z,t_1,\ldots,t_r]/(\pi)\bigr)
 [x_h\mid 1\leq h\leq d,\ h\ne i].
\]
Thus $(\bar x_i,\bar\pi)$ is a nonzero prime ideal of $B$ and
does not contain $\bar x_j$. Since $\bar x_j\in\mathfrak p$,
we obtain a chain of prime ideals
\[
 (0)\subsetneq(\bar x_i,\bar\pi)\subsetneq\mathfrak p.
\]
All three prime ideals are disjoint from $S$, since
$\mathfrak p\cap S=\varnothing$. Their extensions to $S^{-1}B$
therefore form a strictly increasing chain of prime ideals of
length two, contradicting $\dim S^{-1}B=1$.
\end{proof}

\subsection{The norm equation}

\begin{proposition}\label{thm:forms}
Let $k$ be a field of characteristic $p>0$, let $E$ be a finite
\'etale $k$-algebra of rank $d\geq2$, and let $r\geq1$.
Choose a $k$-basis $\beta_1,\ldots,\beta_d$ of $E$.
Put $n=d+r+1$ and let $a_1,\ldots,a_d,z,t_1,\ldots,t_r$
be coordinates on $\A^n_k$. Write $a=(a_1,\ldots,a_d)$ and define
the norm polynomial associated with the basis $\beta_1,\ldots,\beta_d$ by
\[
 N(a)=\Nm_{E/k}\left(\sum_{i=1}^d\beta_i a_i\right)
 \in k[a_1,\ldots,a_d].
\]
Choose a positive integer $e$ such that $p^{e+1}\nmid d$
and put $Q=p^e$. Let $s_1,\ldots,s_r>1$ be pairwise coprime
integers prime to $pd$, and let $h\in k^p[T]$ be monic of degree
$s_1$. Put
\begin{equation}\label{eq:construction-f}
 H=z^p+h(t_1)+\sum_{j=2}^r t_j^{s_j},\qquad f=H^Q+t_1.
\end{equation}
Let $Y\subset\A^n_k$ be the hypersurface defined by $N(a)=f$.
Then $Y$ and $X=Y\times_k\A^1_k$ are smooth geometrically integral
hypersurfaces in $\A^n_k$ and $\A^{n+1}_k$, respectively. For every
field extension $K/k$,
\[
 X_K\simeq_K\A^n_K
       \quad\Longleftrightarrow\quad \Hom_{k\text{-alg}}(E,K)\ne\varnothing .
\]
If $\Hom_{k\text{-alg}}(E,K)=\varnothing$, every action of $\Ga$
on $Y_K$ over $K$ is trivial and
\[
 \operatorname{ML}_K(K[X_K])=K[Y_K],
\]
where $K[Y_K]$ is regarded as a subalgebra of $K[X_K]$ via the
pullback along the projection $X_K\to Y_K$.
\end{proposition}

Throughout this subsection we use the hypotheses and notation of
Proposition~\ref{thm:forms}. Let $K/k$ be a field extension. Put
\[
 H_0=z^p+\sum_{j=1}^r t_j^{s_j},\qquad
 D=K[a_1,\ldots,a_d,z,t_1,\ldots,t_r]/(N-f).
\]
Let $g$ be the largest power of $p$ dividing $d$, and put
$P_0=\prod_{j=1}^r s_j$. Give the polynomial ring
$K[a_1,\ldots,a_d,z,t_1,\ldots,t_r]$ the grading defined by the weights
\begin{equation}\label{eq:weights}
 \wt(a_i)=\frac{pQP_0}{g},\qquad
 \wt(z)=\frac{dP_0}{g},\qquad
 \wt(t_j)=\frac{dpP_0}{g s_j}
 \quad(1\leq i\leq d,\ 1\leq j\leq r).
\end{equation}
These weights induce a filtration on $D$. The polynomial
$N-H_0^Q$ is homogeneous with respect to this grading, so the ring
\begin{equation}\label{eq:graded}
 G=K[a_1,\ldots,a_d,z,t_1,\ldots,t_r]/(N-H_0^Q)
\end{equation}
inherits a grading.

For each $b\in\{z,t_1,\ldots,t_r\}$, put $c_b=p$ if $b=z$ and
$c_b=s_j$ if $b=t_j$. Since $g\mid Q$, $d/g$ is prime to $p$, and
$s_1,\ldots,s_r$ are pairwise coprime and prime to $pd$, the weights
\eqref{eq:weights} satisfy
\begin{equation}\label{eq:weight-divisibility}
 c_b\nmid\wt(b),\qquad c_b\mid\wt(b')\quad
 \text{for every variable $b'\ne b$}.
\end{equation}
Since all the weights are positive, for each such $b$ the only
monomial of weight $\wt(b)$ is $b$ itself.

\begin{lemma}\label{lem:graded}
The schemes $\Spec D$ and $\Spec G$ are geometrically integral over
$K$, and the associated graded ring $\gr D$ of $D$ with respect to
the filtration induced by \eqref{eq:weights} is isomorphic to $G$
as a graded $K$-algebra. If
$\Hom_{k\text{-alg}}(E,K)=\varnothing$, then both $D$ and $G$ are
rigid over $K$.
\end{lemma}

\begin{proof}
Choose a finite Galois extension $L/K$ such that $E\otimes_k L\simeq L^d$.
Let $\sigma_1,\ldots,\sigma_d$ be the distinct $k$-algebra
homomorphisms $E\to L$. The linear functions
\[
 x_i=\sum_{j=1}^d\sigma_i(\beta_j)a_j\qquad(1\leq i\leq d)
\]
form a system of coordinates on $\A^d_L$, and $N=x_1\cdots x_d$.
Over an algebraic closure of $L$, both $x_1\cdots x_d-f$ and
$x_1\cdots x_d-H_0^Q$ are primitive polynomials of degree one in
$x_d$, hence irreducible. Thus $\Spec D$ and $\Spec G$ are
geometrically integral over $K$.

With respect to the weights \eqref{eq:weights}, the highest
homogeneous part of $N-f$ is $N-H_0^Q$, of degree $dpQP_0/g$.
Since the initial form of a product is the product of the initial
forms in the polynomial ring, the initial ideal of $(N-f)$ is
$(N-H_0^Q)$. Consequently, the homomorphism from $G$ to $\gr D$
sending each variable to its initial form is an isomorphism of
graded $K$-algebras. The degree of $N-H_0^Q$ exceeds the weight of
each variable, so the image of each variable in $D$ has its
assigned degree.

Assume now that $\Hom_{k\text{-alg}}(E,K)=\varnothing$. We first show
that $G$ admits no nontrivial homogeneous $\Ga$-action over $K$.
Suppose that $\rho$ is such an action. Put $G_L=G\otimes_K L$ and
let $\rho^{(L)}$ be the action obtained from $\rho$ by extension
of scalars to $L$, given by
\[
 \rho^{(L)}_T=\rho_T\otimes_K\operatorname{id}_L:
 G_L\longrightarrow G_L[T].
\]
By \eqref{eq:weight-divisibility} and Lemma~\ref{lem:weights},
at most one of $z,t_1,\ldots,t_r$ is moved by $\rho$. If all of
them were fixed by $\rho$, then $H_0^Q$ would be fixed by
$\rho^{(L)}$. Since $x_1\cdots x_d=H_0^Q$ in $G_L$, it would
follow from \eqref{eq:product} that all the $x_i$ are fixed by
$\rho^{(L)}$. Since $x_1,\ldots,x_d,z,t_1,\ldots,t_r$ generate
$G_L$ over $L$, the action $\rho^{(L)}$ would be trivial, and hence
so would $\rho$. Let $b$ be the unique element of
$\{z,t_1,\ldots,t_r\}$ moved by $\rho$. By Lemma~\ref{lem:weights},
we have
\[
 \nu(b)=\min\{\nu(u)\mid u\in G,\ \rho_T(u)\ne u\}.
\]

For $0\ne u\in G_L$, put $\nu_L(u)=\deg_T\rho^{(L)}_T(u)$.
Choose a $K$-basis $e_1,\ldots,e_m$ of $L$. For $u_1,\ldots,u_m\in G$
not all zero, we have
\[
 \nu_L\left(\sum_{i=1}^m e_i u_i\right)
 =\max_{i:\,u_i\ne0}\nu(u_i),
\]
since the $e_i$ are linearly independent over $G$ in $G_L$ and
$\rho^{(L)}$ fixes each $e_i$. Consequently, $\nu_L(b)=\nu(b)$ is
the least positive value of $\nu_L$ on $G_L$.

Let $I=(G_L)^{\rho^{(L)}}$, $S=I\setminus\{0\}$ and $F=\Frac I$.
By Lemmas~\ref{lem:slice} and \ref{lem:coprime},
we have $S^{-1}G_L=F[b]$, and the $x_i$ are pairwise coprime in
this polynomial ring. Let $B_0$ be the subfield of $\Frac G_L$
generated over $L$ by the elements of $\{z,t_1,\ldots,t_r\}\setminus\{b\}$.
Since all these elements are invariant, we have $B_0\subseteq F$.
The presentation of $G_L$ shows that $b,x_1,\ldots,x_{d-1}$ are
algebraically independent over $B_0$. Since
$x_d=H_0^Q/(x_1\cdots x_{d-1})$, we have
\[
 B_0\subseteq F\subseteq\Frac G_L=B_0(b,x_1,\ldots,x_{d-1}).
\]
Thus $\Frac G_L$ is a purely transcendental extension of $B_0$,
so $B_0$ is algebraically closed in $F$.

The polynomial $\sum_{j=1}^r t_j^{s_j}$ has nonzero derivative with
respect to $t_1$, so it is not a $p$th power in $L(t_1,\ldots,t_r)$.
Consequently, $H_0$ is irreducible in $L(t_1,\ldots,t_r)[z]$
and hence in $L[z,t_1,\ldots,t_r]$ by Gauss's lemma. Since $H_0$
is monic as a polynomial in $b$, Gauss's lemma also shows that
it is irreducible in $B_0[b]$. Every monic factor of $H_0$ in
$F[b]$ has coefficients algebraic over $B_0$, since its roots are
algebraic over $B_0$. As $B_0$ is algebraically closed in $F$,
we conclude that $H_0$ is irreducible in $F[b]$.

Since $x_1\cdots x_d=H_0^Q$ in $F[b]$ and the $x_i$ are pairwise
coprime, exactly one of them has positive degree in $b$. Since
$\rho^{(L)}$ is obtained from $\rho$ by extension of scalars,
the natural action of $\Gal(L/K)$ on $G_L$, extended to $G_L[T]$
by fixing $T$, commutes with $\rho^{(L)}_T$. Thus $\Gal(L/K)$
preserves $I$ and $F$. It fixes $b$ and permutes the $x_i$ according
to its action on the homomorphisms $\sigma_i$. Hence it fixes
the unique $x_i$ of positive degree in $b$. The corresponding
homomorphism $\sigma_i:E\to L$ is fixed by $\Gal(L/K)$ and thus
has image in $K$, contrary to our assumption. Thus $G$ admits no
nontrivial homogeneous $\Ga$-action over $K$.

The degree filtration on $G$ and the filtration on $D$ induced by
\eqref{eq:weights} both have associated graded ring isomorphic to
$G$. For each of these filtrations and each integer $j$, the component
of index $j$ is spanned over $K$ by the monomials of weight at most $j$
in the chosen generators. Since $G$ is a domain, both filtrations
are admissible proper $\Z$-filtrations in the sense of
\cite[Section~2]{GP}.
We apply the method of Derksen, Hadas, and Makar-Limanov \cite{DHM}
in the form stated in \cite[Theorem~2.2]{GP}: a nontrivial $\Ga$-action
on either $G$ or $D$ over $K$ would induce a nontrivial homogeneous
$\Ga$-action on $G$ over $K$. Hence both $G$ and $D$ are rigid over $K$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{thm:forms}]
By Lemma~\ref{lem:graded}, $Y$ is geometrically integral over $k$.
Since $\partial(N-f)/\partial t_1=-1$, it is also smooth over $k$.
Thus $X=Y\times_k\A^1_k$ is a smooth geometrically integral
hypersurface in $\A^{n+1}_k$.

Let $w$ be the coordinate on the factor $\A^1_K$, so that
$X_K=\Spec D[w]$. Suppose that there is a $k$-algebra homomorphism
$E\to K$. Then $E\otimes_k K\simeq K\times E_1$, where $E_1$ is a
finite \'etale $K$-algebra of rank $d-1$. Choose a $K$-basis
$\gamma_1,\ldots,\gamma_{d-1}$ of $E_1$ and write the image of
$\sum_{i=1}^d\beta_i a_i$ under this isomorphism as
\[
 \left(y,\sum_{i=1}^{d-1}\gamma_i b_i\right).
\]
Then $y,b_1,\ldots,b_{d-1}$ are linear coordinates on $\A^d_K$, and
\[
 N=yM,\qquad M=\Nm_{E_1/K}\left(\sum_{i=1}^{d-1}\gamma_i b_i\right).
\]
Let $\Lambda=K[b_1,\ldots,b_{d-1},t_2,\ldots,t_r]$. Put
$B=\sum_{j=2}^r t_j^{s_j}$ and $t=t_1$. Since $h\in k^p[T]$, there exists $\widetilde h\in k[T]$
such that $\widetilde h(T)^p=h(T^p)$. By Lemma~\ref{lem:line},
$\Lambda[z,t]/(f)\simeq\Lambda[U]$ as $\Lambda$-algebras.
Passing to the quotient by $M$, we obtain a $\Lambda$-algebra
isomorphism
\[
 \Lambda[z,t]/(M,f)\simeq (\Lambda/M\Lambda)[U].
\]
The polynomial $M$ is nonzero, since the norm of $1\in E_1$ is one.
Applying \cite[Theorem~3.10]{GP} with $R=\Lambda$, $\pi_1=M$,
$r_1=1$ and $G=f$, we obtain a $\Lambda$-algebra isomorphism
\[
 D[w]=\Lambda[y,z,t,w]/(My-f)\simeq\Lambda[U,V,W].
\]
Since $\Lambda$ is a polynomial ring in $d+r-2$ variables over $K$,
we have $X_K\simeq_K\A^n_K$.

Conversely, suppose that $\Hom_{k\text{-alg}}(E,K)=\varnothing$.
By Lemma~\ref{lem:graded}, $D$ is rigid over $K$, that is, every
$\Ga$-action on $Y_K$ over $K$ is trivial. By the theorem of
Crachiola and Makar-Limanov \cite[Theorem~3.1]{CM}, we have
\[
 \operatorname{ML}_K(D[w])=D.
\]
Since $D$ has positive transcendence degree over $K$ and the
Makar-Limanov invariant of a polynomial ring over $K$ is $K$,
we have $X_K\not\simeq_K\A^n_K$.
\end{proof}

\section{Recovering the \'etale algebra and the divisor \texorpdfstring{$f=0$}{f=0}}\label{sec:torus}

\subsection{Torus actions and filtrations}

\begin{lemma}\label{lem:torus}
Let $D$ be a $k$-algebra generated by nonzero elements
$b_1,\ldots,b_N$ over a field $k$. Assign nonnegative integral
weights $w_1,\ldots,w_N$ to these generators. For every integer $j$,
let $D_{\leq j}$ be the $k$-span of the monomials of weight at most
$j$ in $b_1,\ldots,b_N$. Suppose that $b_i\notin D_{\leq w_i-1}$
for every $i$ and that
\[
 \gr D=\bigoplus_{j\geq0}D_{\leq j}/D_{\leq j-1}
\]
is a domain rigid over $k$. Then for every action of a $k$-torus
$T$ on $\Spec D$ over $k$, the $k$-algebra homomorphism
$\rho:D\to D\otimes_k k[T]$ induced by the action satisfies
\[
 \rho(D_{\leq j})\subseteq D_{\leq j}\otimes_k k[T]
 \qquad(j\geq0).
\]
\end{lemma}

\begin{proof}
Put $e=\dim T$ and choose a regular system of parameters
$\mathbf u=(u_1,\ldots,u_e)$ in the local ring of $T$ at the
identity. Since $T$ is smooth and integral, its completed local
ring is isomorphic to $k[[\mathbf u]]$, and the natural homomorphism
$k[T]\to k[[\mathbf u]]$ is injective. Denote by
$\rho_{\mathbf u}:D\to D[[\mathbf u]]$ the composite of $\rho$ with
the homomorphism induced by this inclusion. Write
\[
 \rho_{\mathbf u}(a)=\sum_{I\in\Z_{\geq0}^e}c_I(a)\mathbf u^I
 \qquad(a\in D),
\]
where $\mathbf u^I=\prod_{i=1}^e u_i^{I_i}$ and $|I|=I_1+\cdots+I_e$.
For $0\ne a\in D$, let $\deg a$ be the least integer $j$ such that
$a\in D_{\leq j}$. For each fixed $a$, the elements $c_I(a)$ belong
to a finite-dimensional $k$-subspace of $D$, since $\rho(a)$ belongs
to $D\otimes_k k[T]$. Hence the degrees of the nonzero $c_I(a)$
are bounded above.

Suppose that $\rho$ does not preserve the filtration. Then for some
$i$, the element $\rho(b_i)$ does not belong to
$D_{\leq w_i}\otimes_k k[T]$. Since $k[T]\to k[[\mathbf u]]$ is
injective, there is a multi-index $I$ such that $c_I(b_i)\ne0$ and
$\deg c_I(b_i)>w_i$. Consider the set
\begin{equation}\label{eq:torus-ratios}
 \mathcal S=\left\{\frac{\deg c_I(b_i)-w_i}{|I|}\;:\;
 1\leq i\leq N,\ |I|>0,\ c_I(b_i)\ne0\right\}.
\end{equation}
Since $c_0(b_i)=b_i$, the set $\mathcal S$ contains a positive element
$\varepsilon$. Let $M$ be a common upper bound for the numerators
in \eqref{eq:torus-ratios}. For every ratio in $\mathcal S$ greater
than or equal to $\varepsilon$, we have $|I|\leq M/\varepsilon$.
Thus there are only finitely many such ratios, and $\mathcal S$ has
a largest element $\lambda>0$. By the definition of $\lambda$ and
the description of $D_{\leq j}$ in terms of monomials in the generators,
we have
\[
 \deg c_I(a)\leq j+\lambda|I|
 \qquad(a\in D_{\leq j},\ c_I(a)\ne0).
\]

Write $\lambda=m/n$ with positive integers $m,n$. Let $W$ be an
indeterminate and consider the Rees algebra
\[
 \mathcal R=\bigoplus_{j\geq0}D_{\leq\lfloor j/n\rfloor}W^j
 \subseteq D[W].
\]
We have $\mathcal R/(W)\simeq\gr D$. Substituting $W^m\mathbf u$
for $\mathbf u$ in $\rho_{\mathbf u}$ and extending the resulting
homomorphism by fixing $W$ gives a homomorphism
$D[W]\to D[W][[\mathbf u]]$. The inequality above implies that it
restricts to a homomorphism
$\rho^{(W)}_{\mathbf u}:\mathcal R\to\mathcal R[[\mathbf u]]$,
given by
\[
 \rho^{(W)}_{\mathbf u}(aW^j)
 =\sum_I c_I(a)W^{j+m|I|}\mathbf u^I
 \qquad(a\in D_{\leq\lfloor j/n\rfloor}).
\]
For fixed $a$ and $j$, the coefficient $c_I(a)W^{j+m|I|}$ belongs
to $W\mathcal R$ for all sufficiently large $|I|$, since the degrees
of the nonzero $c_I(a)$ are bounded above and $m>0$. Reducing modulo
$W$ therefore gives a $k$-algebra homomorphism
\[
 \bar\rho_{\mathbf u}:\gr D\longrightarrow(\gr D)[\mathbf u].
\]

Let $\mathbf v=(v_1,\ldots,v_e)$ be a second tuple of indeterminates
and let $\mathbf F(\mathbf u,\mathbf v)$ be the tuple of formal power
series expressing the group law on $T$ in the chosen parameters.
Since $\mathbf F$ has zero constant term and linear part
$\mathbf u+\mathbf v$, the tuple
\[
 \mathbf F_W(\mathbf u,\mathbf v)
 =W^{-m}\mathbf F(W^m\mathbf u,W^m\mathbf v)
\]
has coefficients in $k[W]$ and reduces to $\mathbf u+\mathbf v$
modulo $W$. Write $\rho^{(W)}_{\mathbf v}$ for the homomorphism
obtained from $\rho^{(W)}_{\mathbf u}$ by replacing $\mathbf u$
with $\mathbf v$, and extend $\rho^{(W)}_{\mathbf u}$ to
$\mathcal R[[\mathbf v]]$ by applying it to the coefficients of
the formal power series in $\mathbf v$. Since $\rho$ is induced
by an action of $T$, we have
\[
 \rho^{(W)}_{\mathbf u}\circ\rho^{(W)}_{\mathbf v}
 =\rho^{(W)}_{\mathbf F_W(\mathbf u,\mathbf v)},\qquad
 \rho^{(W)}_{\mathbf 0}=\operatorname{id}_{\mathcal R},
\]
where the subscript $\mathbf F_W(\mathbf u,\mathbf v)$ denotes
substitution of this tuple for $\mathbf u$. Reducing these identities
modulo $W$, we obtain
\[
 \bar\rho_{\mathbf u}\circ\bar\rho_{\mathbf v}
 =\bar\rho_{\mathbf u+\mathbf v},\qquad
 \bar\rho_{\mathbf 0}=\operatorname{id}_{\gr D}.
\]
Thus $\bar\rho_{\mathbf u}$ defines an action of $\Ga^e$ on
$\Spec(\gr D)$ over $k$.

Choose $i,I$ for which the maximum in \eqref{eq:torus-ratios}
is attained, and denote by $\bar b_i$ the class of $b_i$ in
$\gr_{w_i}D$. Since $n\deg c_I(b_i)=nw_i+m|I|$, the coefficient
$c_I(b_i)W^{nw_i+m|I|}$ of $\mathbf u^I$ in
$\rho^{(W)}_{\mathbf u}(b_iW^{nw_i})$ has nonzero image in
$\mathcal R/(W)$. Thus the coefficient of $\mathbf u^I$ in
$\bar\rho_{\mathbf u}(\bar b_i)$ is nonzero. Since $|I|>0$,
the action of $\Ga^e$ is nontrivial. The coordinate subgroups
of $\Ga^e$ are isomorphic to $\Ga$ and generate $\Ga^e$,
so the restriction to at least one of them is nontrivial.
This contradicts the rigidity of $\gr D$ over $k$.
\end{proof}

\subsection{Invariant rings of torus actions}
\begin{proposition}\label{prop:quotient}
Let $k$ have characteristic $p>0$. Let $E,E'$ be finite \'etale
$k$-algebras of ranks $d,d'\geq2$ such that
\[
 \Hom_{k\text{-alg}}(E,k)=\Hom_{k\text{-alg}}(E',k)=\varnothing.
\]
Let $Y,Y'$ be hypersurfaces as in Proposition~\ref{thm:forms}
for $E,E'$ respectively, with $Q>d$ and $Q'>d'$. Write their
equations as $N(a)=f$ and $N'(a')=f'$. If $Y\times\A^1$ and
$Y'\times\A^1$ are $k$-isomorphic, then $E\simeq E'$, $r=r'$,
and there is a $k$-algebra isomorphism
\[
 \varphi:k[z',t'_1,\ldots,t'_r]\longrightarrow k[z,t_1,\ldots,t_r]
              \quad\text{with}\quad \varphi(f')=\lambda f
              \quad\text{for some }\lambda\in k^\times .
\]
\end{proposition}

In the following three lemmas and in the proof of
Proposition~\ref{prop:quotient}, let $E,E',Y,Y'$ be as in the
proposition. Put
\[
 D=k[Y],\qquad D'=k[Y'],\qquad
 B=k[z,t_1,\ldots,t_r],\qquad B'=k[z',t'_1,\ldots,t'_{r'}].
\]
We regard $B$ and $B'$ as subalgebras of $D$ and $D'$, respectively,
via the pullbacks along the coordinate projections $Y\to\Spec B$
and $Y'\to\Spec B'$. Consider the tori
\[
\begin{aligned}
 T&=\ker\bigl(\Nm_{E/k}:\operatorname{Res}_{E/k}\Gm\to\Gm\bigr),\\
 T'&=\ker\bigl(\Nm_{E'/k}:\operatorname{Res}_{E'/k}\Gm\to\Gm\bigr).
\end{aligned}
\]
For every $k$-algebra $R$, we identify the tuples $a$ and $a'$ of
coordinates with elements of $E\otimes_k R$ and $E'\otimes_k R$,
respectively, using the chosen bases. The actions of $T$ on $Y$
and $T'$ on $Y'$ are given on $R$-points by
\[
\begin{aligned}
 u\cdot(a,z,t_1,\ldots,t_r)&=(ua,z,t_1,\ldots,t_r),
     &&u\in T(R),\\
 u'\cdot(a',z',t'_1,\ldots,t'_{r'})&=(u'a',z',t'_1,\ldots,t'_{r'}),
     &&u'\in T'(R).
\end{aligned}
\]
The multiplicativity of the norm ensures that these formulas define
actions on $Y$ and $Y'$, respectively.

\begin{lemma}\label{lem:norm-torus-invariants}
For the actions of $T$ on $Y$ and $T'$ on $Y'$ defined above, we have
\[
 D^T=B,\qquad (D')^{T'}=B'.
\]
\end{lemma}

\begin{proof}
It suffices to prove the assertion for $Y$. Choose a splitting field
$L/k$ of $E$ and put $B_L=B\otimes_k L$ and $D_L=D\otimes_k L$.
Let $\beta_1,\ldots,\beta_d$ be the chosen basis of $E$ and let
$\sigma_1,\ldots,\sigma_d$ be the distinct $k$-algebra homomorphisms
$E\to L$. The linear functions
\[
 x_i=\sum_{j=1}^d\sigma_i(\beta_j)a_j\qquad(1\leq i\leq d)
\]
form a system of coordinates on $\A^d_L$, and $N=x_1\cdots x_d$.
Thus
\[
 D_L=B_L[x_1,\ldots,x_d]/(x_1\cdots x_d-f).
\]
Under the isomorphism $E\otimes_k L\simeq L^d$ given by the
homomorphisms $\sigma_i$, we have
\[
 T_L=\{(\lambda_1,\ldots,\lambda_d)\in(\Gm^d)_L:
                  \lambda_1\cdots\lambda_d=1\},
\]
and the action of $T_L$ on $\A^d_L$ is given by
\[
 (\lambda_1,\ldots,\lambda_d)\cdot(x_1,\ldots,x_d)
    =(\lambda_1x_1,\ldots,\lambda_dx_d).
\]
Hence a monomial $x_1^{m_1}\cdots x_d^{m_d}$ is $T_L$-invariant
if and only if $m_1=\cdots=m_d$. It follows that
\[
 (B_L[x_1,\ldots,x_d])^{T_L}=B_L[x_1\cdots x_d].
\]
Since $T_L$ is a split torus, taking invariants is exact. Moreover,
$x_1\cdots x_d-f$ is $T_L$-invariant. Hence
\[
 (D_L)^{T_L}=B_L[x_1\cdots x_d]/(x_1\cdots x_d-f)\simeq B_L,
\]
and the natural homomorphism $B_L\to (D_L)^{T_L}$ is an isomorphism.
Since the formation of invariant rings commutes with extension of
the ground field, we obtain $D^T=B$.
\end{proof}

\begin{lemma}\label{lem:torus-fixes-B}
For every action of a $k$-torus $S$ on $Y$, we have $B\subseteq D^S$.
Similarly, for every action of a $k$-torus $S$ on $Y'$, we have
$B'\subseteq (D')^S$.
\end{lemma}

\begin{proof}
It suffices to prove the first assertion. Let
$\rho:D\to D\otimes_k k[S]$ be the $k$-algebra homomorphism
induced by the action of $S$ on $Y$. By Lemma~\ref{lem:graded},
the associated graded ring of $D$ with respect to the filtration
defined by \eqref{eq:weights} is rigid over $k$.
Hence, by Lemma~\ref{lem:torus}, the homomorphism $\rho$
preserves this filtration.

Since $Q>d$, the weights of $z,t_1,\ldots,t_r$ are less than
the common weight of $a_1,\ldots,a_d$. By the observation following
\eqref{eq:weight-divisibility}, the only monomial of weight $\wt(b)$
is $b$ itself for each $b\in\{z,t_1,\ldots,t_r\}$. Since $\rho$
preserves the filtration, we have
\begin{equation}\label{eq:torus-triangular}
 \rho(b)=b\otimes\chi_b+P_b,
 \qquad b\in\{z,t_1,\ldots,t_r\},
\end{equation}
where $\chi_b\in k[S]$ and $P_b$ is a polynomial in the
variables of weight less than $\wt(b)$ with coefficients in $k[S]$.
In particular, $\rho(B)\subseteq B\otimes_k k[S]$.

Let $\rho_B:B\to B\otimes_k k[S]$ be the restriction of $\rho$.
Denote by $\Delta:k[S]\to k[S]\otimes_k k[S]$ the homomorphism
induced by the group multiplication $S\times_k S\to S$,
and by $e\in S(k)$ the identity element.
Since $\rho_B$ defines an action of $S$ on $\Spec B$, we have
\begin{equation}\label{eq:torus-coaction}
 (\rho_B\otimes\operatorname{id})\circ\rho_B
 =(\operatorname{id}\otimes\Delta)\circ\rho_B.
\end{equation}
Applying both sides of \eqref{eq:torus-coaction} to $b$
and comparing the coefficients of $b$, we obtain
\[
 \Delta(\chi_b)=\chi_b\otimes\chi_b.
\]
Moreover, evaluation at $e$ sends $\rho_B(b)$ to $b$,
so $\chi_b(e)=1$. Thus $\chi_b$ is a character of $S$.

Let $\pi:Y\to\Spec B$ be the morphism defined by the
inclusion $B\subset D$. Since $\rho_B$ is the restriction
of $\rho$, the morphism $\pi$ is $S$-equivariant.
Choose an isomorphism $E\otimes_k\kk\simeq\kk^d$ and denote
by $x_1,\ldots,x_d$ the corresponding coordinates on $\A^d_{\kk}$.
For every point $v\in(\Spec B)(\kk)$, the fiber
$\pi_{\kk}^{-1}(v)$ is the hypersurface in $\A^d_{\kk}$
defined by
\[
 x_1\cdots x_d=f(v).
\]
Since $d\geq2$, we have
\begin{equation}\label{eq:reducible-fibers}
 \pi_{\kk}^{-1}(v)\text{ is reducible}
 \quad\Longleftrightarrow\quad f(v)=0.
\end{equation}
The action of $S_{\kk}$ on $\Spec(B\otimes_k\kk)$ therefore
preserves the zero locus of $f$.

For every $\tau\in S(\kk)$, denote by $\rho_\tau$ the
automorphism of $B\otimes_k\kk$ obtained from $\rho_B$
by extension of scalars and evaluation at $\tau$.
Since $\Spec(B/(f))$ is geometrically integral over $k$
by Lemma~\ref{lem:line}, the functions $f$ and $\rho_\tau(f)$
define reduced closed subschemes of $\Spec(B\otimes_k\kk)$
with the same underlying closed set. Hence they generate
the same ideal. Since $(B\otimes_k\kk)^\times=\kk^\times$,
there exists $\lambda_\tau\in\kk^\times$ such that
\begin{equation}\label{eq:torus-preserves-f}
 \rho_\tau(f)=\lambda_\tau f.
\end{equation}

Taking the homogeneous parts of highest degree in
\eqref{eq:torus-preserves-f} with respect to the weights
\eqref{eq:weights} and using \eqref{eq:torus-triangular}, we obtain
\[
 \chi_z(\tau)^{pQ}z^{pQ}
 +\sum_{j=1}^r\chi_{t_j}(\tau)^{s_jQ}t_j^{s_jQ}
 =\lambda_\tau\left(z^{pQ}+\sum_{j=1}^r t_j^{s_jQ}\right).
\]
Comparing the coefficients of $z^{pQ}$ and $t_j^{s_jQ}$ gives
\[
 \chi_z(\tau)^{pQ}=\chi_{t_j}(\tau)^{s_jQ}=\lambda_\tau
 \qquad(1\leq j\leq r).
\]
Recall that
\[
 f=H^Q+t_1,\qquad
 H=z^p+h(t_1)+\sum_{j=2}^r t_j^{s_j}.
\]
Since $Q$ is a positive power of $p$ and $P_{t_1}$
does not involve $t_1$, differentiating
\eqref{eq:torus-preserves-f} with respect to $t_1$ gives
\[
 \lambda_\tau
 =\frac{\partial\rho_\tau(t_1)}{\partial t_1}
 =\chi_{t_1}(\tau).
\]
Consequently,
\[
 \chi_z(\tau)^{pQ}=\chi_{t_j}(\tau)^{s_jQ}=\chi_{t_1}(\tau)
 \qquad(1\leq j\leq r).
\]
Since these equalities hold for every $\tau\in S(\kk)$,
they give the following equalities in $k[S]$:
\begin{equation}\label{eq:torus-characters}
 \chi_z^{pQ}=\chi_{t_j}^{s_jQ}=\chi_{t_1}\qquad(1\leq j\leq r).
\end{equation}
Taking $j=1$ in \eqref{eq:torus-characters}, we obtain
$\chi_{t_1}^{s_1Q-1}=1$. Since the character group of $S_{\kk}$
is torsion free and $s_1Q>1$, we have $\chi_{t_1}=1$.
It follows from \eqref{eq:torus-characters} that all the
characters $\chi_b$ are trivial.

We now prove that $\rho_B(b)=b\otimes1$ for every
$b\in\{z,t_1,\ldots,t_r\}$ by induction on $\wt(b)$.
Write
\[
 P_b=\sum_M M\otimes c_M,
\]
where $M$ ranges over the monomials in the variables
of weight less than $\wt(b)$ and $c_M\in k[S]$.
By the induction hypothesis, $\rho_B(M)=M\otimes1$.
Applying both sides of \eqref{eq:torus-coaction} to $b$
and comparing the coefficients of $M$, we obtain
\[
 \Delta(c_M)=c_M\otimes1+1\otimes c_M.
\]
Thus every $c_M$ defines a homomorphism $S\to\Ga$.
Since every homomorphism from a torus to $\Ga$ is trivial,
we have $c_M=0$ for every $M$. Consequently, $P_b=0$,
which completes the induction.
\end{proof}

\begin{lemma}\label{lem:recover-etale}
Let $\Phi:D'\xrightarrow{\sim}D$ be a $k$-algebra
isomorphism such that $\Phi(B')=B$. Then
$\Phi(f')=\lambda f$ for some $\lambda\in k^\times$,
and $E\simeq E'$ as $k$-algebras.
\end{lemma}

\begin{proof}
Let $\varphi:B'\xrightarrow{\sim}B$ be the restriction of $\Phi$.
Denote by $\psi:Y\xrightarrow{\sim}Y'$ and
$\theta:\Spec B\xrightarrow{\sim}\Spec B'$ the isomorphisms
induced by $\Phi$ and $\varphi$, respectively, and by
$\pi:Y\to\Spec B$ and $\pi':Y'\to\Spec B'$ the coordinate
projections. We have
\[
 \pi'\circ\psi=\theta\circ\pi.
\]
For every $v\in(\Spec B)(\kk)$, the isomorphism $\psi_{\kk}$
restricts to an isomorphism
\[
 \pi_{\kk}^{-1}(v)\xrightarrow{\sim}
 (\pi'_{\kk})^{-1}(\theta_{\kk}(v)).
\]
By \eqref{eq:reducible-fibers}, applied to $\pi$ and $\pi'$,
we obtain
\[
 f(v)=0\quad\Longleftrightarrow\quad\varphi(f')(v)=0.
\]
Since the schemes $\Spec(B/(f))$ and $\Spec(B'/(f'))$
are geometrically integral by Lemma~\ref{lem:line},
the functions $f$ and $\varphi(f')$ define reduced closed
subschemes of $\Spec(B\otimes_k\kk)$ with the same underlying
closed set. Hence
\[
 f(B\otimes_k\kk)=\varphi(f')(B\otimes_k\kk).
\]
By faithful flatness of $B\otimes_k\kk$ over $B$, we have
$(f)=(\varphi(f'))$ in $B$. Since $B^\times=k^\times$,
we obtain $\Phi(f')=\varphi(f')=\lambda f$ for some
$\lambda\in k^\times$.

Choose a finite Galois extension $L/k$ splitting both $E$ and $E'$.
Let $Z\subset\Spec B$ and $Z'\subset\Spec B'$ be the closed
subschemes defined by $f=0$ and $f'=0$, respectively.
Since $\varphi(f')=\lambda f$, the isomorphism $\theta$
restricts to an isomorphism $Z\xrightarrow{\sim}Z'$.
Consequently, $\psi$ restricts to an isomorphism
\[
 \pi^{-1}(Z)\xrightarrow{\sim}(\pi')^{-1}(Z').
\]

Let $\beta_1,\ldots,\beta_d$ be the chosen basis of $E$.
For every $\sigma\in\Hom_{k\text{-alg}}(E,L)$, put
\[
 x_\sigma=\sum_{i=1}^d\sigma(\beta_i)a_i.
\]
The functions $x_\sigma$ form a system of linear coordinates
on $\A^d_L$. In these coordinates the equation of $Y_L$ is
$\prod_\sigma x_\sigma=f$.
The irreducible components of $\pi_L^{-1}(Z_L)$ are the
closed subschemes $V(x_\sigma)\subset Y_L$ defined by the
vanishing of the restrictions of the functions $x_\sigma$
to $Y_L$. Indeed, each of these subschemes is isomorphic to
\[
 Z_L\times_L\A^{d-1}_L
\]
and hence is integral by Lemma~\ref{lem:line}.
The bijection
\[
 \Hom_{k\text{-alg}}(E,L)\longrightarrow
 \{\text{irreducible components of }\pi_L^{-1}(Z_L)\},
 \qquad \sigma\longmapsto V(x_\sigma),
\]
is $\Gal(L/k)$-equivariant. Applying the same argument to
$E'$ and $Y'$, we obtain a $\Gal(L/k)$-equivariant bijection
\[
 \Hom_{k\text{-alg}}(E',L)\longrightarrow
 \{\text{irreducible components of }(\pi'_L)^{-1}(Z'_L)\}.
\]
Since $\psi$ is defined over $k$, the isomorphism
\[
 \psi_L|_{\pi_L^{-1}(Z_L)}:
 \pi_L^{-1}(Z_L)\xrightarrow{\sim}(\pi'_L)^{-1}(Z'_L)
\]
induces a $\Gal(L/k)$-equivariant bijection between the sets
of irreducible components of these schemes. Thus the
$\Gal(L/k)$-sets $\Hom_{k\text{-alg}}(E,L)$ and
$\Hom_{k\text{-alg}}(E',L)$ are isomorphic, and hence
$E\simeq E'$ as $k$-algebras.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:quotient}]
Choose a $k$-isomorphism
\[
 \Psi:Y\times_k\A^1_k\xrightarrow{\sim}Y'\times_k\A^1_k
\]
and let $w,w'$ be the coordinates on the respective affine line
factors. Since neither $E$ nor $E'$ admits a $k$-algebra
homomorphism to $k$, Proposition~\ref{thm:forms} identifies the
Makar-Limanov invariants of $D[w]$ and $D'[w']$ over $k$ with $D$
and $D'$, respectively.
Thus the pullback $\Psi^*:D'[w']\xrightarrow{\sim}D[w]$ restricts
to a $k$-algebra isomorphism $\Phi:D'\xrightarrow{\sim}D$.
Denote by $\psi:Y\xrightarrow{\sim}Y'$ the isomorphism induced
by $\Phi$.

Consider the action of $T'$ on $Y$ given by
\[
 (u',y)\longmapsto\psi^{-1}(u'\cdot\psi(y)).
\]
By Lemma~\ref{lem:norm-torus-invariants}, the invariant ring
for this action is $\Phi(B')$. Hence
Lemma~\ref{lem:torus-fixes-B} gives $B\subseteq\Phi(B')$.
Similarly, considering the action of $T$ on $Y'$ given by
\[
 (u,y')\longmapsto\psi(u\cdot\psi^{-1}(y')),
\]
we obtain $B'\subseteq\Phi^{-1}(B)$.
Thus $\Phi(B')=B$.

Let $\varphi:B'\xrightarrow{\sim}B$ be the restriction of $\Phi$.
Since $\dim B=r+1$ and $\dim B'=r'+1$, we have $r=r'$.
By Lemma~\ref{lem:recover-etale}, we have $E\simeq E'$
as $k$-algebras and $\varphi(f')=\lambda f$ for some
$\lambda\in k^\times$.
\end{proof}

\section{Distinguishing the forms}\label{sec:separation}

\subsection{A filtration of the polynomial ring}
In this subsection, let $k$ be a field of characteristic $p>0$,
let $r\geq1$, and let $Q\geq p$ be a power of $p$. Let
$s,s_2,\ldots,s_r$ be integers greater than one and prime to $p$,
and let $h\in k^p[T]$ be monic of degree $s$. Let
$\widetilde h\in k[T]$ be the polynomial satisfying
$\widetilde h(T)^p=h(T^p)$. In the polynomial ring
$B=k[z,t,t_2,\ldots,t_r]$ put
\[
 H=z^p+h(t)+\sum_{i=2}^r t_i^{s_i},\qquad f=H^Q+t,
\]
\[
 \eta=z+\widetilde h(-H^{Q/p}),\qquad m=Q(s-1).
\]
In applications to Proposition~\ref{thm:forms}, we identify $B$ with
the subalgebra $k[z,t_1,\ldots,t_r]\subset k[Y]$ by setting $t=t_1$
and take $s=s_1$. With this identification, $f$ is the polynomial
in \eqref{eq:construction-f}.

In $B$ we have $t=f-H^Q$ and
\begin{equation}\label{eq:relation}
 \eta^p+\sum_{i=2}^r t_i^{s_i}
        +h(f-H^Q)-h(-H^Q)-H=0 .
\end{equation}
Let $P=k[A,U,V,T_2,\ldots,T_r]$ be a polynomial ring over $k$
and put
\[
 g=V^p+\sum_{i=2}^r T_i^{s_i}+h(A-U^Q)-h(-U^Q)-U.
\]
By \eqref{eq:relation}, the $k$-algebra homomorphism
$\theta:P\to B$ sending $A,U,V,T_i$ to $f,H,\eta,t_i$,
respectively, induces an isomorphism
\[
 P/(g)\xrightarrow{\sim}B.
\]
Indeed, denoting by $\bar A,\bar U,\bar V,\bar T_i$ the classes
of the corresponding indeterminates in $P/(g)$, its inverse sends
$z$ to $\bar V-\widetilde h(-\bar U^{Q/p})$, $t$ to
$\bar A-\bar U^Q$, and $t_i$ to $\bar T_i$ for $2\leq i\leq r$.

Assume $m>p$ and $m>s_i$ for $2\leq i\leq r$. Give $P$ the
grading defined by the rational weights
\begin{equation}\label{eq:secondweights}
 \wt(A)=0,\quad\wt(U)=1/m,\quad
 \wt(V)=1/p,\quad\wt(T_i)=1/s_i\quad (2\leq i\leq r),
\end{equation}
and endow $B$ with the quotient filtration via $\theta$.
The homogeneous part of $g$ of highest weight is
\[
 g_0=V^p+\sum_{i=2}^r T_i^{s_i}+sA(-U^Q)^{s-1}.
\]
The polynomial $g_0$ has degree one in $A$. Its coefficients,
$s(-U^Q)^{s-1}$ and $V^p+\sum_{i=2}^r T_i^{s_i}$, are relatively
prime in $k[U,V,T_2,\ldots,T_r]$, so $g_0$ is irreducible by
Gauss's lemma. Since the initial ideal of the principal ideal
$(g)$ is generated by $g_0$, the homomorphism $\theta$ induces
an isomorphism of graded $k$-algebras
\[
 P/(g_0)\xrightarrow{\sim}\gr B,
\]
sending the classes of $A,U,V,T_i$ to the initial forms of
$f,H,\eta,t_i$, respectively. In particular, $\gr B$ is a domain.

For $0\ne u\in B$, denote by $\deg u$ its degree with respect to
the filtration \eqref{eq:secondweights}, and put $\deg 0=-\infty$.
Since $\gr B$ is a domain, the degree function on $B$ extends
uniquely to $\Frac B$ by the formula
\[
 \deg(u/v)=\deg u-\deg v\qquad(u\in B,\ 0\ne v\in B).
\]
For $u,v\in\Frac B$ we have
\[
 \deg(uv)=\deg u+\deg v,\qquad
 \deg(u+v)\leq\max\{\deg u,\deg v\}.
\]
By \eqref{eq:secondweights} and the inequalities $m>p$ and
$m>s_i$ for $2\leq i\leq r$, we have
\[
 \{u\in B:\deg u\leq0\}=k[f],\qquad
 \{u\in B:\deg u\leq1/m\}=k[f]+k[f]H.
\]
The smallest positive degree attained on $B$ is $1/m$.

\begin{lemma}\label{lem:volume}
With the hypotheses and notation of this subsection, put
$F=\Frac B$. Let
\[
 \Omega^\bullet_{F/k}=\bigoplus_{\ell\geq0}\Omega^\ell_{F/k},
 \qquad \Omega^0_{F/k}=F,
\]
be the exterior algebra of the $F$-vector space $\Omega^1_{F/k}$
of K\"ahler differentials. The degree function on $F$ defined using
\eqref{eq:secondweights} extends to a function
\[
 \deg:\Omega^\bullet_{F/k}\longrightarrow\Q\cup\{-\infty\}
\]
with $\deg 0=-\infty$ such that, for every $g\in F^\times$, $u\in B$
and $\omega,\omega'\in\Omega^\bullet_{F/k}$, we have
\[
 \begin{gathered}
 \deg(g\omega)=\deg g+\deg\omega,\qquad
 \deg(\omega+\omega')\leq\max\{\deg\omega,\deg\omega'\},\\
 \deg(du)\leq\deg u,\qquad
 \deg(\omega\wedge\omega')\leq\deg\omega+\deg\omega'.
 \end{gathered}
\]
Moreover,
\[
 \deg(dz\wedge dt\wedge dt_2\wedge\cdots\wedge dt_r)
      =\delta_m:=\frac1p+\frac1m+\sum_{i=2}^r\frac1{s_i}-1 .
\]
\end{lemma}

\begin{proof}
Differentiating \eqref{eq:relation} over $k$ gives
\begin{equation}\label{eq:derivative}
           dH=h'(t)df+\sum_{i=2}^r s_i t_i^{s_i-1}dt_i.
\end{equation}
We have $df=dt$, and the definition of $\eta$ shows that
$d\eta-dz$ is a multiple of $dH$. Since $s$ is prime to $p$,
we have $h'(t)\ne0$. Thus \eqref{eq:derivative} shows that
the forms $d\eta,dH,dt_2,\ldots,dt_r$ form a basis of
$\Omega^1_{F/k}$.

Put $u_0=\eta$, $u_1=H$, and $u_i=t_i$ for $2\leq i\leq r$.
For each subset $I\subseteq\{0,\ldots,r\}$, let
$du_I=\bigwedge_{i\in I}du_i$, with the factors ordered by
increasing indices, and put $du_{\varnothing}=1$. The elements
$du_I$ form a basis of $\Omega^\bullet_{F/k}$ over $F$.
For a nonzero element
\[
 \omega=\sum_{I\subseteq\{0,\ldots,r\}}g_I\,du_I,
 \qquad g_I\in F,
\]
put
\[
 \deg\omega=
 \max_{I:\,g_I\ne0}
 \left(\deg g_I+\sum_{i\in I}\deg u_i\right).
\]
This function extends the degree function on $F$. The assertions
concerning multiplication by elements of $F$, addition, and wedge
products follow from the corresponding properties of the degree
function on $F$ and the definition of $\deg\omega$.

Since $\deg t=Q/m$, we have $\deg h'(t)=1$. Solving
\eqref{eq:derivative} for $df$ gives $\deg df\leq0$.
Since $\deg du_i=\deg u_i$ for $0\leq i\leq r$, the inequality
$\deg du\leq\deg u$ follows by differentiating a polynomial
representative of $u$ of minimal weight in $P$. Finally,
\[
 dz\wedge dt\wedge\bigwedge_{i=2}^r dt_i
   =\frac{1}{h'(t)}\,d\eta\wedge dH\wedge\bigwedge_{i=2}^r dt_i .
\]
By the definition of the degree function on $\Omega^\bullet_{F/k}$,
the right-hand side has degree $\delta_m$.
\end{proof}

\subsection{Comparison of two filtrations}

\begin{proposition}\label{prop:volume}
Let $k$ have characteristic $p>0$, fix $r\geq1$, a power $Q\geq p$
of $p$, and integers $s_i>1$ prime to $p$ for $2\leq i\leq r$.
For $\nu=1,2$ let
\[
 \begin{aligned}
 B_\nu&=k[z_\nu,t_\nu,t_{\nu,2},\ldots,t_{\nu,r}],\\
 H_\nu&=z_\nu^p+h_\nu(t_\nu)+\sum_{i=2}^r t_{\nu,i}^{s_i},
     &f_\nu&=H_\nu^Q+t_\nu ,
 \end{aligned}
\]
where $h_\nu\in k^p[T]$ is monic of degree $s^{(\nu)}>1$
prime to $p$. Put $m_\nu=Q(s^{(\nu)}-1)$. Suppose $m_\nu>p$,
$m_\nu>s_i$ for $i\geq2$ and
\[
     \delta_{m_\nu}=\frac1p+\frac1{m_\nu}
                         +\sum_{i=2}^r\frac1{s_i}-1<0 .
\]
If a $k$-isomorphism $\varphi:B_2\to B_1$ carries $f_2$
to $\lambda f_1$ for some $\lambda\in k^\times$, then
$m_1=m_2$ and
\[
        \varphi(H_2)=bH_1+C(f_1)
        \qquad(b\in k^\times,\ C\in k[T]).
\]
\end{proposition}

\begin{proof}
Use \eqref{eq:secondweights} on each ring, with
$\eta_\nu=z_\nu+\widetilde h_\nu(-H_\nu^{Q/p})$, where
$\widetilde h_\nu(T)^p=h_\nu(T^p)$. Write $\deg_\nu$ for
these degrees. Put
\[
 \begin{gathered}
 a=\deg_1\varphi(H_2),\qquad c=\deg_1\varphi(\eta_2),\qquad
 b_i=\deg_1\varphi(t_{2,i}),\\
 M=\max\bigl(\{m_2a\}\cup\{s_i b_i:2\leq i\leq r\}\bigr).
 \end{gathered}
\]
Each degree in this definition is positive since $\varphi$
identifies the degree-zero rings. In \eqref{eq:relation} the
difference involving $h_2$ has degree at most $m_2$ in $H_2$,
so $pc\leq M$. Applying $\varphi$ to a representation of minimal
weight yields
\begin{equation}\label{eq:comp}
               \deg_1\varphi(u)\leq M\deg_2 u
                             \qquad(0\ne u\in B_2).
\end{equation}

For $\nu=1,2$, put
\[
 \Omega_\nu=d\eta_\nu\wedge df_\nu\wedge
 \bigwedge_{i=2}^r dt_{\nu,i}
 =dz_\nu\wedge dt_\nu\wedge\bigwedge_{i=2}^r dt_{\nu,i}.
\]
Then $\Omega_\nu$ generates the free $B_\nu$-module
$\Omega^{r+1}_{B_\nu/k}$. We also denote by $\varphi$ the
induced map on differential forms. Since $\varphi$ is a
$k$-algebra isomorphism and $B_1^\times=k^\times$, we have
$\varphi(\Omega_2)=\mu\Omega_1$ for some $\mu\in k^\times$.
By Lemma~\ref{lem:volume}, we have
\[
 \deg_1\varphi(\Omega_2)=\delta_{m_1},\qquad
 \deg_1 d\varphi(f_2)\leq0.
\]

Suppose first that $M=m_2a$. By \eqref{eq:derivative},
\begin{equation}\label{eq:comparison-wedge-H}
 d\eta_2\wedge dH_2\wedge\bigwedge_{i=2}^r dt_{2,i}
 =h_2'(t_2)\Omega_2.
\end{equation}
Since $\varphi(t_2)=\lambda f_1-\varphi(H_2)^Q$, we have
$\deg_1\varphi(t_2)=Qa$ and
$\deg_1\varphi(h_2'(t_2))=Q(s^{(2)}-1)a=M$.
Applying $\varphi$ to \eqref{eq:comparison-wedge-H} and using
Lemma~\ref{lem:volume}, we obtain
\begin{equation}\label{eq:comparison-bound}
 \delta_{m_1}+M\leq c+a+\sum_{i=2}^r b_i.
\end{equation}

Suppose now that $M=s_j b_j$ for some $2\leq j\leq r$.
By \eqref{eq:derivative},
\begin{equation}\label{eq:comparison-wedge-t}
 d\eta_2\wedge df_2\wedge
 \bigwedge_{i=2}^{j-1}dt_{2,i}\wedge dH_2\wedge
 \bigwedge_{i=j+1}^r dt_{2,i}
 =s_j t_{2,j}^{s_j-1}\Omega_2.
\end{equation}
Applying $\varphi$ to \eqref{eq:comparison-wedge-t} and using
Lemma~\ref{lem:volume}, we obtain
\[
 \delta_{m_1}+(s_j-1)b_j
 \leq c+a+\sum_{\substack{2\leq i\leq r\\i\ne j}} b_i.
\]
Since $M=s_j b_j$, we obtain \eqref{eq:comparison-bound} also
in this case. Since $pc\leq M$, $m_2a\leq M$ and
$s_i b_i\leq M$ for $2\leq i\leq r$, it follows that
\begin{equation}\label{eq:deltabound}
 \delta_{m_1}\leq c+a+\sum_{i=2}^r b_i-M\leq M\delta_{m_2}.
\end{equation}

Define $M'$ for $\varphi^{-1}$ in the same way as $M$ for
$\varphi$. Applying \eqref{eq:comp} and \eqref{eq:deltabound}
to both isomorphisms, we obtain
\begin{equation}\label{eq:comparison-composition}
 \begin{gathered}
  \deg_2 u\leq M'\deg_1\varphi(u)\leq MM'\deg_2 u
  \qquad(0\ne u\in B_2),\\
  \delta_{m_1}\leq M\delta_{m_2}\leq MM'\delta_{m_1}.
 \end{gathered}
\end{equation}
Taking $u=H_2$ in \eqref{eq:comparison-composition} gives
$MM'\geq1$, whereas the inequality for $\delta_{m_1}$ gives
$MM'\leq1$ since $\delta_{m_1}<0$. Hence $MM'=1$. Substituting
$M'=1/M$ into \eqref{eq:comparison-composition}, we obtain
\[
 \deg_1\varphi(u)=M\deg_2 u\quad(0\ne u\in B_2),
 \qquad \delta_{m_1}=M\delta_{m_2}.
\]

Since $1/m_\nu$ is the smallest positive degree in $B_\nu$,
we have $1/m_1=M/m_2$. Put
\[
 \kappa=\frac1p+\sum_{i=2}^r\frac1{s_i}-1.
\]
Substituting $\delta_{m_\nu}=1/m_\nu+\kappa$ into the equality
$\delta_{m_1}=M\delta_{m_2}$ gives $\kappa=M\kappa$.
Since $\kappa<0$, we obtain $M=1$ and $m_1=m_2$.

Thus $\varphi$ preserves degrees and identifies the subrings
$k[f_\nu]$ and the modules
$k[f_\nu]+k[f_\nu]H_\nu$ of elements of degree at most
$1/m_\nu$. It therefore induces an isomorphism
\[
 \frac{k[f_2]+k[f_2]H_2}{k[f_2]}
 \xrightarrow{\sim}
 \frac{k[f_1]+k[f_1]H_1}{k[f_1]}.
\]
These are free modules of rank one over the respective rings
$k[f_\nu]$, generated by the classes of $H_\nu$.
Consequently,
\[
 \varphi(H_2)=bH_1+C(f_1),
 \qquad b\in k[f_1]^\times=k^\times,\quad C\in k[T].
\]
\end{proof}

\subsection{An explicit family}

\begin{proof}[Proof of Theorem~\ref{thm:count}]
Set $r=n-d-1$ and fix a power $Q>d$ of $p$. Choose distinct primes
$s_2,\ldots,s_r$ prime to $pd$ such that
\[
 \frac1p+\sum_{i=2}^r\frac1{s_i}<1.
\]
Let $D_0$ be the prime-to-$p$ part of $d\prod_{i=2}^r s_i$.
For each positive integer $u$ prime to $p$, put $s=1+pD_0u$
and $m=Q(s-1)$. Then $s$ is prime to $pd\prod_{i=2}^r s_i$,
$p\mid(s-1)$, and $p^2\nmid(s-1)$. For all sufficiently large
$u$, we have
\[
 s>p^2+1,\qquad m>\max\{p,s_2,\ldots,s_r\},\qquad
 \delta_m=\frac1p+\frac1m+\sum_{i=2}^r\frac1{s_i}-1<0.
\]
In particular, there are infinitely many integers $s$ satisfying
these conditions.

For each such $s$ and each $\xi\in k$, let $Y_{s,\xi}$ be the
hypersurface $Y$ constructed in Proposition~\ref{thm:forms} with
$s_1=s$ and
\begin{equation}\label{eq:ha}
 h_\xi(T)=T^s+T^{s-p^2}+\xi^pT .
\end{equation}
Put $X_{s,\xi}=Y_{s,\xi}\times_k\A^1_k$. By Proposition~\ref{thm:forms},
for every field extension $K/k$, we have
\[
 (X_{s,\xi})_K\simeq_K\A^n_K
 \quad\Longleftrightarrow\quad
 \Hom_{k\text{-alg}}(E,K)\ne\varnothing.
\]
By Propositions~\ref{prop:quotient} and \ref{prop:volume}, if
$X_{s,\xi}\simeq_k X_{s',\xi'}$, then $Q(s-1)=Q(s'-1)$, and hence
$s=s'$.

It remains to distinguish $\xi$ for a fixed $s$. Let $\xi,\xi'\in k$
and suppose that the forms corresponding to $h_\xi$ and $h_{\xi'}$
are isomorphic. Put
\[
 B=k[z,t,t_2,\ldots,t_r],\qquad
 B'=k[z',t',t'_2,\ldots,t'_r].
\]
In these rings put
\[
 \begin{aligned}
 H&=z^p+h_\xi(t)+\sum_{i=2}^r t_i^{s_i}, & f&=H^Q+t,\\
 H'&=(z')^p+h_{\xi'}(t')+\sum_{i=2}^r (t'_i)^{s_i},
 & f'&=(H')^Q+t'.
 \end{aligned}
\]
By Propositions~\ref{prop:quotient} and \ref{prop:volume}, there is
a $k$-algebra isomorphism $\varphi:B'\xrightarrow{\sim}B$ such that
\[
 \varphi(f')=\lambda f,\qquad
 \varphi(H')=bH+C(f),\qquad
 \varphi(t')=b^Qt+B_0(f),
\]
where $b,\lambda\in k^\times$, $C\in k[T]$, and
$B_0(T)=(\lambda-b^Q)T-C(T)^Q$.

By \eqref{eq:derivative} and the equality $df=dt$, we have
\[
 dH\wedge df=\sum_{i=2}^r s_i t_i^{s_i-1}dt_i\wedge dt.
\]
Since the $s_i$ are prime to $p$, the zero scheme of this
section of $\Omega^2_{B/k}$ is defined by the ideal
$(t_i^{s_i-1}\mid 2\leq i\leq r)$. Its underlying reduced
closed subscheme is defined by the ideal $I=(t_2,\ldots,t_r)$.
Put $I'=(t'_2,\ldots,t'_r)\subset B'$. Since
\[
 d\varphi(H')\wedge d\varphi(f')=b\lambda\,dH\wedge df,
\]
we have $\varphi(I')=I$. Thus $\varphi$ induces an isomorphism
\[
 \psi:B'/I'\xrightarrow{\sim}B/I.
\]
Denote by $\bar g$ the image of an element $g$ of $B$ or $B'$
in the corresponding quotient ring. We have
\[
 B/I=k[\bar z,\bar t],\qquad B'/I'=k[\bar z',\bar t'],
\]
\[
 d\bar H=h_\xi'(\bar t)d\bar t,\qquad
 d\bar H'=h_{\xi'}'(\bar t')d\bar t'.
\]
Moreover, $d\bar f=d\bar t$ and $d\bar f'=d\bar t'$, so
$d\psi(\bar t')=\lambda\,d\bar t$. Applying the isomorphism on
modules of differentials induced by $\psi$ to the identity for
$d\bar H'$, we obtain
\[
 \lambda h_{\xi'}'\bigl(b^Q\bar t+B_0(\bar f)\bigr)d\bar t
 =d\psi(\bar H')=\bigl(bh_\xi'(\bar t)+C'(\bar f)\bigr)d\bar t.
\]
Consequently,
\begin{equation}\label{eq:comparison}
 \lambda h_{\xi'}'\bigl(b^Q\bar t+B_0(\bar f)\bigr)
       =b h_\xi'(\bar t)+C'(\bar f).
\end{equation}
Here $\bar f$ and $\bar t$ are algebraically independent since
$\bar f=(\bar z^p+h_\xi(\bar t))^Q+\bar t$ is monic of positive
degree in $\bar z$.

Since $p\mid(s-1)$, differentiating \eqref{eq:ha} gives
\[
 h_\xi'(T)=T^{s-1}+T^{s-p^2-1}+\xi^p.
\]
Regard \eqref{eq:comparison} as an equality in $k[\bar f][\bar t]$.
Comparing the coefficients of $\bar t^{s-1-p}$, we obtain
\[
 \lambda\binom{s-1}{p}(b^Q)^{s-1-p}B_0(\bar f)^p=0.
\]
In $k[T]$ we have
$(1+T)^{s-1}=(1+T^p)^{(s-1)/p}$, so the binomial coefficient
$\binom{s-1}{p}$ equals $(s-1)/p$ in $k$ and is nonzero since
$p^2\nmid(s-1)$. Thus $B_0=0$. From the equality
\[
 (\lambda-b^Q)\bar f=C(\bar f)^Q
\]
we obtain $\lambda=b^Q$ by differentiating with respect to
$\bar f$, and hence $C=0$.

The equality \eqref{eq:comparison} now takes the form
\[
 \lambda^s \bar t^{s-1}+\lambda^{s-p^2}\bar t^{s-p^2-1}+\lambda(\xi')^p
 =b\bigl(\bar t^{s-1}+\bar t^{s-p^2-1}+\xi^p\bigr).
\]
Since $s>p^2+1$, comparison of the coefficients of the two
positive powers of $\bar t$ gives
$\lambda^s=b=\lambda^{s-p^2}$. Hence $\lambda^{p^2}=1$.
Since $k$ has characteristic $p$, we obtain $\lambda=1$ and
$b=1$. Comparing the constant coefficients, we obtain
$(\xi')^p=\xi^p$, so $\xi'=\xi$.

Thus the forms $X_{s,\xi}$ are pairwise nonisomorphic over $k$.
Since $s$ ranges over a countably infinite set and $\xi$ over $k$,
we obtain $\max(\aleph_0,|k|)$ distinct $k$-isomorphism classes
of forms satisfying the splitting criterion in
Theorem~\ref{thm:count}.

On the other hand, every form of $\A^n$ over $k$ is affine,
since affineness descends under extension of the ground field.
The upper bound follows because every finitely generated
$k$-algebra admits a finite presentation and there are at most
$\max(\aleph_0,|k|)$ such presentations over $k$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:finite}]
Apply the construction in the proof of Theorem~\ref{thm:count}
with $k=\F_q$ and $E=\F_{q^d}$. There is an $\F_q$-embedding
$\F_{q^d}\hookrightarrow\F_{q^m}$ if and only if $d\mid m$.
\end{proof}

\begin{remark}
Taking $E=\F_{q^2}\times\F_{q^3}$ in
Theorem~\ref{thm:count}, we obtain, for every $n\geq7$,
infinitely many pairwise nonisomorphic forms of $\A^n$
over $\F_q$ that split over $\F_{q^m}$ if and only if
$2\mid m$ or $3\mid m$.

By Proposition~\ref{prop:quotient}, the isomorphism class
over $k$ of a form constructed in the proof of
Theorem~\ref{thm:count} determines the $k$-algebra $E$
up to isomorphism, whereas its splitting extensions
need not determine $E$. For example, the algebras
$\F_{q^2}\times\F_{q^4}$ and $(\F_{q^2})^3$ have the
same rank and determine the same splitting extensions.
\end{remark}

\begin{remark}\label{rem:quadratic}
Let $k$ be a field of characteristic $p>0$ and let $E/k$ be a
separable quadratic field extension. Choose $\theta\in E\setminus k$
and fix a power $Q>2$ of $p$. Let $a_1,a_2,z,t,w$ be coordinates
on $\A^5_k$. For every odd integer $s>p$ prime to $p$, let
$X_s\subset\A^5_k$ be the hypersurface defined by
\[
 \Nm_{E/k}(a_1+\theta a_2)=z^{pQ}+t^{sQ}+t.
\]
By Proposition~\ref{thm:forms}, $X_s$ splits over a field extension
$K/k$ if and only if $E$ admits a $k$-embedding into $K$.
Since $m=Q(s-1)>p$ and $1/p+1/m<1$,
Propositions~\ref{prop:quotient} and \ref{prop:volume} show that
the $X_s$ are pairwise nonisomorphic over $k$.

In particular, taking $k=\F_q$, $E=\F_{q^2}$ and $Q=p^2$,
we obtain infinitely many pairwise nonisomorphic fourfolds
over every finite field that split precisely over extensions
of even degree.
\end{remark}

\section{Forms over imperfect fields}
\label{sec:pure}

\subsection{Forms of the line}
Let $L/k$ be a nontrivial finite purely inseparable extension of
fields of characteristic $p>0$. Choose elements $A_1,\ldots,A_l$
of $L\setminus k$ such that $L=k(A_1,\ldots,A_l)$, and a power
$q$ of $p$ with $L^q\subseteq k$. For $c\in k$ set
\begin{equation}\label{eq:pure}
 B_c(x)=A_1(cx+x^p)+\sum_{j=2}^l A_jx^{p^j},\qquad
 C_c:\quad y^q=x+B_c(x)^q .
\end{equation}
The right side belongs to $k[x]$. The curve $C_c$ is a form of
the additive group of the type in \cite[Theorem~2.1]{Russell}.
We give the splitting and comparison arguments for this family.

\begin{lemma}\label{lem:pure}
With the hypotheses and notation of this subsection, for every
$c\in k$ the curve $C_c$ is smooth and geometrically integral over
$k$. Let $K/k$ be a field extension. If there is a $k$-embedding
$L\hookrightarrow K$, then $(C_c)_K\simeq_K\A^1_K$. Otherwise every
$K$-morphism $\A^m_K\to(C_c)_K$ is constant for $m\geq1$.
If $c,c'\in k$ and $C_c\simeq_k C_{c'}$, then there is
$u\in k^\times$ such that $u^{qp}=u$ and $c'=cu^{1-q}$.
\end{lemma}

\begin{proof}
The coefficients of $B_c(x)$ generate $L$ over $k$, since the
coefficient of $x^{p^j}$ is $A_j$ for $1\leq j\leq l$. By
\cite[Theorem~2.1 and Corollary~2.3.1]{Russell}, the curve $C_c$
is a form of the additive group with smallest splitting field $L$.
In particular, $C_c$ is smooth and geometrically integral over $k$.
By \cite[Lemma~1.2]{Russell}, a form of the additive group splits
as a group if and only if it splits as a curve. Thus for every field
extension $K/k$, we have
\[
 (C_c)_K\simeq_K\A^1_K
 \quad\Longleftrightarrow\quad
 \Hom_{k\text{-alg}}(L,K)\ne\varnothing.
\]

Suppose that there is no $k$-embedding $L\hookrightarrow K$.
Since $(C_c)_K$ is a nontrivial form of the additive group, every
$K$-morphism $\A^1_K\to(C_c)_K$ is constant
(see \cite[14.69 and~14.71]{Milne}). Since $K$ is infinite,
restricting a $K$-morphism $\A^m_K\to(C_c)_K$ to lines parallel
to the coordinate axes shows that it is constant.

Let $\varphi\colon C_c\xrightarrow{\sim}C_{c'}$ be a
$k$-isomorphism, and write $x',y'$ for the coordinate functions
on $C_{c'}$. Since the equations defining $C_{c'}$ are additive,
translation by any $k$-point of $C_{c'}$ is a $k$-automorphism.
Composing $\varphi$ with translation by $-\varphi(0,0)$, we may
assume that $\varphi(0,0)=(0,0)$.

Over $L$, the functions $v=y-B_c(x)$ and
$v'=y'-B_{c'}(x')$ are coordinates on $(C_c)_L$ and $(C_{c'})_L$,
respectively, since $x=v^q$ and $y=v+B_c(v^q)$, and similarly
for $x'$ and $y'$. Since $\varphi_L$ preserves the origins, we have
$\varphi_L^*(v')=uv$ for some $u\in L^\times$. Hence
\[
 \varphi_L^*(x')=u^q x,\qquad
 \varphi_L^*(y')=uy+B_{c'}(u^q x)-uB_c(x).
\]
Since the defining equation of $C_c$ is monic of degree $q$
in $y$, its coordinate ring is a free $k[x]$-module with basis
$1,y,\ldots,y^{q-1}$. As $\varphi_L^*(y')$ belongs to $k[C_c]$,
comparison of its coefficients in this basis over $L[x]$ gives
\[
 u\in k^\times,\qquad B_{c'}(u^q x)-uB_c(x)\in k[x].
\]
In particular, the coefficients of $x$ and $x^p$ in this
polynomial satisfy
\[
 A_1(c'u^q-cu)\in k,\qquad A_1(u^{qp}-u)\in k.
\]
Since $A_1\notin k$ and $c,c',u\in k$, we obtain
$c'u^q=cu$ and $u^{qp}=u$. Thus $c'=cu^{1-q}$.
\end{proof}

\begin{lemma}\label{lem:retract}
Let $L/k$ and $C_c,C_{c'}$ be as in \eqref{eq:pure}.
Let $V$ be a geometrically integral affine $k$-variety.
Suppose that $V$ is a retract of $\A^m_k$ for some $m\geq1$,
that is, there exist $k$-morphisms
\[
 i\colon V\to\A^m_k,\qquad \pi\colon\A^m_k\to V
\]
such that $\pi\circ i=\operatorname{id}_V$.
Then every $k$-isomorphism
\[
 \varphi\colon V\times_k C_c\xrightarrow{\sim}V\times_k C_{c'}
\]
induces a unique $k$-isomorphism
$\psi\colon C_c\xrightarrow{\sim}C_{c'}$ such that
\[
 \operatorname{pr}_{C_{c'}}\circ\varphi
 =\psi\circ\operatorname{pr}_{C_c}.
\]
\end{lemma}

\begin{proof}
Put $K=k(C_c)$ and
$g=\operatorname{pr}_{C_{c'}}\circ\varphi$.
Since $C_c$ is geometrically integral, $k$ is algebraically
closed in $K$. Thus there is no $k$-embedding $L\hookrightarrow K$.

Let $g_K\colon V_K\to(C_{c'})_K$ be the restriction of $g$
to the generic fiber of $\operatorname{pr}_{C_c}$.
By Lemma~\ref{lem:pure}, the morphism
$g_K\circ\pi_K\colon\A^m_K\to(C_{c'})_K$ is constant.
Since $\pi_K\circ i_K=\operatorname{id}_{V_K}$, the morphism
$g_K$ is also constant.

Put $v_0=\pi(0)\in V(k)$ and define
$\psi\colon C_c\to C_{c'}$ by $\psi(x)=g(v_0,x)$.
The morphisms $g$ and $\psi\circ\operatorname{pr}_{C_c}$
agree on the generic fiber of $\operatorname{pr}_{C_c}$.
Since $V\times_k C_c$ is integral and $C_{c'}$ is separated,
they agree everywhere. The surjectivity of
$\operatorname{pr}_{C_c}$, which admits a section, implies
the uniqueness of $\psi$.

Applying the same argument to $\varphi^{-1}$, we obtain
a morphism $\psi'\colon C_{c'}\to C_c$ such that
\[
 \operatorname{pr}_{C_c}\circ\varphi^{-1}
 =\psi'\circ\operatorname{pr}_{C_{c'}}.
\]
It follows that
\[
 \operatorname{pr}_{C_c}
 =\psi'\circ\psi\circ\operatorname{pr}_{C_c},
\]
so $\psi'\circ\psi=\operatorname{id}_{C_c}$.
Similarly, $\psi\circ\psi'=\operatorname{id}_{C_{c'}}$.
Thus $\psi$ is an isomorphism.
\end{proof}

\subsection{Products with forms of the affine line}

\begin{proof}[Proof of Theorem~\ref{thm:mixed}]
For part~(1), put $X_c=C_c\times_k\A^{n-1}_k$ for $c\in k$.
By \eqref{eq:pure}, $X_c$ is a hypersurface in $\A^{n+1}_k$,
and it is smooth over $k$ by Lemma~\ref{lem:pure}.
Let $K/k$ be a field extension. If there is a $k$-embedding
$L\hookrightarrow K$, then $(C_c)_K\simeq_K\A^1_K$ by
Lemma~\ref{lem:pure}, so $(X_c)_K\simeq_K\A^n_K$.
Conversely, an isomorphism $\A^n_K\xrightarrow{\sim}(X_c)_K$
followed by the projection onto $(C_c)_K$ gives a surjective
$K$-morphism $\A^n_K\to(C_c)_K$. By Lemma~\ref{lem:pure},
there is a $k$-embedding $L\hookrightarrow K$.

Let $c,c'\in k$ and let $\varphi:X_c\xrightarrow{\sim}X_{c'}$ be a
$k$-isomorphism. Since $\A^{n-1}_k$ is a retract of $\A^n_k$,
Lemma~\ref{lem:retract} shows that $\varphi$ induces a $k$-isomorphism
$C_c\xrightarrow{\sim}C_{c'}$. By Lemma~\ref{lem:pure}, we have
$c'=cu^{1-q}$ for some $u\in k^\times$ satisfying $u^{qp}=u$.
For each $c$, there are only finitely many such $c'$, since
$u$ is a root of $T^{qp}-T$. Since $L/k$ is nontrivial and
purely inseparable, $k$ is imperfect and hence infinite.
Thus we obtain $|k|$ pairwise nonisomorphic hypersurfaces over $k$.

For part~(2), choose $Y$ as in Proposition~\ref{thm:forms} with
$r=n-d-1$ and with $Q$ divisible by $q$. Put $Z_c=Y\times_k C_c$
for $c\in k$. As in part~(1), the projection onto $(C_c)_K$
shows that an isomorphism $(Z_c)_K\simeq_K\A^n_K$ implies
$\Hom_{k\text{-alg}}(L,K)\ne\varnothing$. If
$\Hom_{k\text{-alg}}(L,K)\ne\varnothing$, then
$(Z_c)_K\simeq_K Y_K\times_K\A^1_K$ by Lemma~\ref{lem:pure}.
By Proposition~\ref{thm:forms}, in this case
$(Z_c)_K\simeq_K\A^n_K$ if and only if
$\Hom_{k\text{-alg}}(E,K)\ne\varnothing$.

We next realize $Z_c$ as a hypersurface in $\A^{n+1}_k$.
Recall that $Y$ is defined by the equation $N(a)=H^Q+t_1$, where
$a=(a_1,\ldots,a_d)$ and $H=z^p+h(t_1)+\sum_{j=2}^r t_j^{s_j}$.
Let $x,y$ be the coordinate functions on $C_c$. On $Z_c$ put
\[
 u=x+N(a),\qquad v=y+H^{Q/q}.
\]
Since $y^q=x+B_c(x)^q$ by \eqref{eq:pure} and $N(a)=H^Q+t_1$,
we have
\[
 x=u-N(a),\qquad t_1=u+B_c(u-N(a))^q-v^q.
\]
Let $a_1,\ldots,a_d,z,t_2,\ldots,t_r,U,V$ be coordinates on
$\A^{n+1}_k$ and put
\[
 \tau=U+B_c(U-N(a))^q-V^q.
\]
Let $W_c\subset\A^{n+1}_k$ be the hypersurface defined by
\[
 N(a)=\left(z^p+h(\tau)+\sum_{j=2}^r t_j^{s_j}\right)^Q+\tau.
\]
The morphism $Z_c\to W_c$ given by the functions
$a_1,\ldots,a_d,z,t_2,\ldots,t_r,u,v$ is an isomorphism.
Its inverse is given by
\[
 x=U-N(a),\quad t_1=\tau,\quad
 y=V-\left(z^p+h(\tau)+\sum_{j=2}^r t_j^{s_j}\right)^{Q/q},
\]
with the remaining coordinates unchanged. Since $Y$ and $C_c$ are
smooth over $k$ by Proposition~\ref{thm:forms} and Lemma~\ref{lem:pure},
respectively, so is their product $Z_c$, and hence $W_c$.

Choose a $k$-algebra homomorphism $E\to\kk$ and let $F\subset\kk$
be its image. Then $F/k$ is a finite separable field extension.
By Proposition~\ref{thm:forms}, we have
$Y_F\times_F\A^1_F\simeq_F\A^n_F$. Since the composite
\[
 Y_F\xrightarrow{y\mapsto(y,0)}Y_F\times_F\A^1_F
 \xrightarrow{\operatorname{pr}_1}Y_F
\]
is the identity on $Y_F$, the variety $Y_F$ is a retract of
$\A^n_F$ in the sense of Lemma~\ref{lem:retract}.

Identify $L$ with its image under the unique $k$-embedding
$L\hookrightarrow\kk$ and let $LF$ be the compositum of $L$ and $F$
in $\kk$. Since $F/k$ is separable and $L/k$ is purely inseparable,
we have $F\cap L=k$. Thus the generators $A_1,\ldots,A_l$ of $L/k$
used in \eqref{eq:pure} generate $LF$ over $F$ and all lie outside
$F$. Moreover, $(LF)^q\subseteq F$, since $L^q\subseteq k$.
Let $c,c'\in k$ and suppose that $\varphi:Z_c\xrightarrow{\sim}Z_{c'}$
is a $k$-isomorphism. Applying Lemma~\ref{lem:retract} to
$\varphi_F$, we obtain an $F$-isomorphism
$(C_c)_F\xrightarrow{\sim}(C_{c'})_F$. By Lemma~\ref{lem:pure},
there is a $u\in F^\times$ such that $u^{qp}=u$ and $c'=cu^{1-q}$.
Since there are only finitely many such $u$ and $k$ is infinite,
we obtain $|k|$ distinct $k$-isomorphism classes of the varieties $Z_c$.

Let $\rho$ be an action of $\Ga$ on $Z_c$ over $k$ and put
$M=k(Z_c)$. Since both $Y$ and $C_c$ are geometrically integral,
so is $Z_c$. Hence $k$ is algebraically closed in $M$, and
there is no $k$-embedding $L\hookrightarrow M$.

The orbit of the generic point of $Z_c$ under $\rho$ defines
a morphism $\A^1_M\to(Z_c)_M$. By Lemma~\ref{lem:pure},
its composite with the projection onto $(C_c)_M$ is constant.
Evaluating this composite at zero and using the inclusion
$k[Z_c][T]\subset M[T]$, we conclude that the homomorphism
$k[Z_c]\to k[Z_c][T]$ induced by the action sends every
$a\in k[C_c]$ to $a$.

Thus $\rho$ induces an action of $\Ga$ on the generic fiber
$Y_{k(C_c)}$ over $k(C_c)$. Since $C_c$ is geometrically
integral, $k$ is algebraically closed in $k(C_c)$.
Every $k$-algebra homomorphism $E\to k(C_c)$ therefore
has image contained in $k$. Consequently,
\[
 \Hom_{k\text{-alg}}(E,k(C_c))=\varnothing.
\]
By Proposition~\ref{thm:forms}, the action on the generic fiber
is trivial. Hence $\rho$ is trivial.
\end{proof}

\subsection*{AI disclosure}
The author used ChatGPT (OpenAI) to help develop and draft mathematical
arguments and examples, search the literature, edit the prose, and
prepare the \LaTeX{} source. The author is responsible for the final text,
including its mathematical claims, proofs, and references.

\subsection*{Acknowledgements}
The author is grateful to Professor Alexey Kanel-Belov for introducing him to various problems in affine algebraic geometry. He also thanks Alexander Frolov and Ivan Dorofeev for useful discussions.

The study has been funded within the framework of the HSE University Basic Research Program
(HSE-BR-2025-060).

\bibliographystyle{amsplain}
\bibliography{forms_7}
\end{document}